\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{float}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{quoted}{Theorem}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\dashint}{\mathop{\kern0.16em-\kern-0.56em\int}\nolimits}
\title{Sharp Local Smoothing for the Hermite Wave}
\author{%
Jiecheng Chen$^{1}$ \qquad Dashan Fan$^{1,2}$ \qquad Ziyao Liu$^{3,*}$\\[6pt]
\small $^{1}$Department of Mathematical Science, Zhejiang Normal University,\\[-1pt]
\small Jinhua, Zhejiang 321004, P. R. China\\[3pt]
\small $^{2}$Department of Mathematical Science, University of Wisconsin--Milwaukee,\\[-1pt]
\small Milwaukee, Wisconsin 53201, USA\\[3pt]
\small $^{3}$General Education College (Department of Military and Physical Education),\\[-1pt]
\small Jinhua University of Vocational Technology, Jinhua, Zhejiang 321016, P. R. China\\[3pt]
\small $^*$Corresponding author: \href{mailto:zyliu0604@163.com}{zyliu0604@163.com}}
\hypersetup{pdftitle={Sharp Local Smoothing for the Hermite Wave},pdfauthor={Jiecheng Chen, Dashan Fan, Ziyao Liu}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Let $H=-\Delta+|x|^2$ on $\R^d$, $d\ge2$. We determine
the regularity for joint $L^p_{t,x}$ estimates for
$\cos(t\sqrt H)$ and $e^{it\sqrt H}$. For $1\le p<2$ the
sharp Bessel potential order is $d(1/p-1/2)$, and for
$p>2(d+1)/d$ it is $d/2-(d+1)/p$, with equality in both
cases. For $2<p\le2(d+1)/d$, every positive order suffices,
whereas zero order fails even in weak type. For $0<p<1$
no ordinary Bessel potential estimate holds at any order.
On local Hardy--Sobolev spaces the sharp order is
$d(1/p-1/2)$, including equality. At each positive critical
order the Besov estimate holds precisely for summability
index $q\le p$. We use local Hardy atoms, mass-dependent
Klein--Gordon kernel estimates and the critical Euclidean
wave estimate.
\end{abstract}



\section{Introduction}

Let $J=(1-\Delta)^{1/2}$. We use the Bessel potential
(quasi-)norm $\|f\|_{L_s^p}=\|J^sf\|_p$.
Set
\[
 C_H(t)=\cos(t\sqrt H),\qquad U_H(t)=e^{it\sqrt H},
\]
and
\[
 \begin{gathered}
 p_c=\frac{2(d+1)}d,\qquad p_*=2+\frac4{d+1},\\
 s_p=\frac d2-\frac{d+1}p,\qquad a_p=d\left(\frac1p-\frac12\right).
 \end{gathered}
\]
For $f\in\mathcal S(\R^d)$ the target estimate is
\begin{equation}\label{eq:intro-target}
 \|Tf\|_{L^p([0,1]\times\R^d)}
   \lesssim \|f\|_{L_s^p},\qquad T\in\{C_H(t),U_H(t)\}.
\end{equation}
All norms of $f$ below are defined using $\Delta$, not $H$.
For $0<p<1$, $L_s^p$ denotes the quasi-norm
$\|J^sf\|_p$ on Schwartz functions, not a Hardy--Sobolev
space. We write $h_s^p=\{f:J^sf\in h^p\}$ with
$\|f\|_{h_s^p}=\|J^sf\|_{h^p}$, where $h^p$ is the
local real Hardy space \cite{Goldberg}.
For earlier Hermite wave estimates see \cite{DPR,Thangavelu}.
We refer to \cite{ThangaveluBook} for Hermite expansions.

For the fixed-time regularity of Fourier integral operators see
\cite{SSS}. Local smoothing for the Euclidean wave equation was
initiated by Sogge \cite{Sogge91} and developed in
\cite{MSS92,MSS93}. The decoupling approach began with Wolff
\cite{Wolff}; see also \cite{BD}. For the planar wave equation
and improvements in higher dimensions, see \cite{GWZ,GLMX},
respectively. Variable-coefficient local smoothing is treated in
\cite{MSS93,BHS}.

\begin{quoted}[Schippa {\cite[Theorem~1.4]{Schippa}}]
Let $d\ge2$ and $p\ge 2(d+2)/d$. The estimate
\eqref{eq:intro-target} holds for $T=C_H(t)$ and $s>s_p$.
\end{quoted}

On a cube centered at $x_0$, the phase of the Hermite
parametrix is reduced to the Klein--Gordon phase
$\sqrt{|\xi|^2+|x_0|^2}$ \cite[Sections~2--3]{Schippa}.
If $|\xi|\sim N$, the normalized mass is $|x_0|/N$.
It may vary from zero to infinity. We control this parameter
by an exact lift to one additional spatial variable.
To reach the positive Sobolev equality, we compare the
oscillatory kernels at two scales and then sum over
sparse families of observation balls. The gain for small
mass in the estimates above the bilinear threshold is retained
in this comparison. We sum the annuli by a sharp-function
argument of the type in \cite{PRS}.

\begin{quoted}[Euclidean critical annular estimate {\cite[Theorem~1.2]{OpenAI}}]
Let $n\ge2$, $q=2n/(n-1)$, and let $\vartheta$ be a smooth
annular cutoff on $\R^n$. For $N\ge2$,
\[
 \|e^{it|D|}\vartheta(D/N)g\|_{L^q([1,2]\times\R^n)}
 \lesssim [\log(2+N)]^{2/q}\|g\|_q .
\]
\end{quoted}

\begin{theorem}\label{thm:upper}
Let $d\ge2$ and $0<p<\infty$. Set $X_s^p=h_s^p$ for
$0<p<1$ and $X_s^p=L_s^p$ for $1\le p<\infty$.
For either $T=C_H(t)$ or $T=U_H(t)$, the estimate
\[
 \|Tf\|_{L^p([0,1]\times\R^d)}\lesssim\|f\|_{X_s^p}
\]
holds if and only if
\[
 \begin{cases}
 s\ge a_p,&0<p<2,\\
 s\ge0,&p=2,\\
 s>0,&2<p\le p_c,\\
 s\ge s_p,&p>p_c.
 \end{cases}
\]
The same conditions characterize the estimate with
$L^{p,\infty}$ on the left.
For $0<p<1$, neither propagator satisfies, for any $s\in\R$,
\[
 \|Tf\|_{L^{p,\infty}([0,1]\times\R^d)}
 \lesssim\|f\|_{L_s^p}
\]
for all Schwartz functions.
\end{theorem}

Figure~\ref{fig:sharp-range} illustrates the sharp range
in Theorem~\ref{thm:upper}.

{\setlength{\intextsep}{7pt}\begin{figure}[H]
\centering
\begin{tikzpicture}[x=6.45cm,y=2.95cm,font=\small,
  ordinary/.style={line width=1.1pt,blue!65!black},
  hardy/.style={line width=1.1pt,orange!65!black}]
  \def\xc{.375}
  \fill[blue!9] (0,.5) -- (\xc,0) -- (.5,0) --
    (1,.5) -- (1,1.20) -- (0,1.20) -- cycle;
  \fill[orange!16] (1,.5) -- (1.60,1.10) --
    (1.60,1.20) -- (1,1.20) -- cycle;
  \draw[->,thin] (-.045,0) -- (1.68,0) node[right] {$x=1/p$};
  \draw[->,thin] (0,-.05) -- (0,1.28) node[above] {$s$};
  \draw[densely dotted,gray] (0,.5) -- (1,.5);
  \draw[densely dashed,gray] (0,.5) -- (0,1.20);
  \draw[ordinary] (0,.5) -- (\xc,0);
  \draw[ordinary,densely dashed] (\xc,0) -- (.5,0);
  \draw[ordinary] (.5,0) -- (1,.5);
  \draw[ordinary] (1,.5) -- (1,1.20);
  \draw[hardy] (1,.5) -- (1.60,1.10);
  \draw[blue!65!black,fill=white,line width=.9pt] (0,.5) circle[radius=2pt];
  \draw[blue!65!black,fill=white,line width=.9pt] (\xc,0) circle[radius=2pt];
  \fill[blue!65!black] (.5,0) circle[radius=2pt];
  \fill[blue!65!black] (1,.5) circle[radius=2pt];
  \node[below left=1pt] at (0,0) {$0$};
  \node[left=3pt] at (0,.5) {$d/2$};
  \node[below=4pt] at (\xc,0) {$x_c$};
  \node[below=4pt] at (.5,0) {$1/2$};
  \node[below=4pt] at (1,0) {$1$};
  \draw[thin] (1,.025) -- (1,-.025);
  \node[above,rotate=-35,anchor=south] at (.135,.32)
    {$d/2-(d+1)x$};
  \node[above,rotate=26,anchor=south] at (.74,.24)
    {$d(x-1/2)$};
  \node[blue!65!black] at (.50,.85) {$L_s^p$};
  \node[orange!65!black,align=center] at (1.23,1.06) {$h_s^p$ only};
  \node[gray,align=center,font=\scriptsize] at (1.30,.27)
    {No ordinary $L_s^p$ bound};
  \node[below] at (.45,-.14) {$x_c=\dfrac{d}{2(d+1)}$};
\end{tikzpicture}
\caption{Sharp regularity: blue, Bessel potential spaces;
orange, Hardy--Sobolev spaces ($0<p<1$). Solid lower boundaries
are included; the dashed boundary is excluded even in weak type.
The orange half-line extends to all $x>1$. The location of $x_c$
is shown for $d=3$; $p=\infty$ is excluded.}
\label{fig:sharp-range}
\end{figure}}

\begin{theorem}\label{thm:besov}
Let $0<p<2$ or $p>p_c$, and let $0<q\le\infty$. Put
\[
 \sigma_p=\begin{cases}a_p,&0<p<2,\\s_p,&p>p_c.\end{cases}
\]
For either propagator in \eqref{eq:intro-target}, the estimate
\[
 \|Tf\|_{L^p([0,1]\times\R^d)}\lesssim \|f\|_{B^{\sigma_p}_{p,q}}
\]
holds if and only if $q\le p$. The Besov space is defined
by the ordinary Fourier dyadic decomposition.
\end{theorem}

\begin{theorem}\label{thm:zero}
Let $d\ge2$ and $2<p\le p_c=2(d+1)/d$. Neither
$\cos(t\sqrt H)$ nor $e^{it\sqrt H}$ maps $L^p(\R^d)$
boundedly to $L^{p,\infty}([0,1]\times\R^d)$. In fact for each choice of propagator $T$ there
exist $f_N\in C_c^\infty(B(0,2\sqrt d))$, $\|f_N\|_p=1$, such
that
\[
 \|Tf_N\|_{L^{p,\infty}([0,1]\times\R^d)}
 \gtrsim_{d,p}(\log N)^{(d-1)(1/2-1/p)}.
\]
The index $N$ comes from the free annular example. No annular
Fourier support is asserted for the compactly supported functions.
\end{theorem}

\begin{proposition}\label{thm:main}
Let $d\ge2$. There exist $f_h\in C_c^\infty(\R^d)$,
$0<h<1$, supported in balls of radius independent of $h$, with
$\|f_h\|_{p_c}\lesssim1$, such that
\[
 \|Tf_h\|_{L^{p_c,q}([0,1]\times\R^d)}
 \gtrsim_q (\log(1/h))^{1/q},\qquad 0<q<\infty,
 \qquad T\in\{\cos(t\sqrt H),e^{it\sqrt H}\}.
\]
Moreover, if $p>p_c$ and $\|Tf\|_{L^p([0,1]\times\R^d)}
\lesssim\|f\|_{L_s^p}$ for $s\ge0$, then $s\ge d/2-(d+1)/p$.
\end{proposition}

Theorem~\ref{thm:zero} shows that the zero-order equality in \cite[Conjecture~1.1, arXiv version~1]{Schippa} is thus false. For $p>p_c$ the exact threshold is $s=s_p$, with the order as predicted
after (11) of \cite{Schippa}. The proofs for $p>2$ use Theorem~B, from the preprint
\cite{OpenAI}; the high-mass estimate also uses
\cite[Corollary~12.1]{OpenAI}. The argument for $0<p<2$
is independent of these estimates. For $1<p<2$ we use
local $L^2$ estimates; at $p=1$ we retain the mass in the
fixed-time kernel bounds. For $0<p<1$ we use local Hardy
atoms. The elliptic regime $|x|\sim|\xi|$ gives sharpness.

Section~\ref{sec:lift} proves the uniform Klein--Gordon estimates and sums the annuli.
Section~\ref{sec:sharpness} establishes the necessary conditions for $p>2$.
Section~\ref{sec:small-p} treats $0<p<2$.
The local parametrix and its converse are proved in Appendix~\ref{sec:reverse}.

Throughout, $C$ denotes a positive constant, which may vary from line to line.
We write $A\lesssim B$ if $A\le CB$ and $A\sim B$ if $A\lesssim B$ and $B\lesssim A$.
We denote by $\|\cdot\|_p$ the $L^p(\mathbb R^d)$ (quasi-)norm unless another domain is specified.

\section{Klein--Gordon estimates}\label{sec:lift}

For a fixed smooth annular cutoff $\chi$ in $\R^d$, set
\[
 S_{\mu}g(x,t)=e^{it\omega_\mu(D)}\chi(D)g(x),\qquad
 \omega_\mu(\xi)=\sqrt{|\xi|^2+\mu^2}.
\]
For $2\le p\le\infty$, we first prove, uniformly in $N\ge2$ and $\mu\ge0$,
\begin{equation}\label{eq:kg}
 \|S_{\mu}g\|_{L^p([-N,N]\times\R^d)}
 \lesssim_{p,\varepsilon}N^{1/p+\sigma(p)+\varepsilon}\|g\|_p,
 \qquad \sigma(p)=\max\{0,d/2-(d+1)/p\}.
\end{equation}
It suffices to prove this for $p=p_c$. Indeed, Plancherel gives
the bound $CN^{1/2}$ at $p=2$. At $p=\infty$, let $K_{\mu,t}$
be the inverse Fourier transform of $e^{it\omega_\mu}\chi$.
For an integer $L>d/2$, Cauchy--Schwarz and Plancherel give
\[
 \|K_{\mu,t}\|_1
 \lesssim (1+|t|)^{d/2}
 \sum_{|\alpha|\le L}(1+|t|)^{-|\alpha|}
    \|\partial_\xi^\alpha(e^{it\omega_\mu}\chi)\|_2
 \lesssim (1+|t|)^{d/2}.
\]
The derivatives of positive order of $\omega_\mu$ are uniformly
bounded on $\operatorname{supp}\chi$. Interpolation from $p_c$ to
$2$ and to $\infty$ gives \eqref{eq:kg}; the interpolated exponent
above $p_c$ is $1/p+d/2-(d+1)/p$, up to $\varepsilon$.

For $\mu\ge N$, the derivatives of all orders of
$\omega_\mu(\xi)-\mu=|\xi|^2/(\omega_\mu(\xi)+\mu)$ are
$O(\mu^{-1})$ on the fixed annulus. The multiplier
$e^{it(\omega_\mu-\mu)}\chi$ therefore has an inverse transform
uniformly bounded in $L^1$ for $|t|\le N$. We may assume $\mu\le N$.

Let $\kappa$ be a nonnegative even smooth function supported in
$[-\delta,\delta]$, with integral one. We choose $\delta>0$ small
below. Let $\psi(y)=\int e^{iy\eta}\kappa(\eta)\,d\eta$ and put
\[
 h=\chi(D)g,\qquad F(x,y)=h(x)e^{i\mu y}\psi(y/N).
\]
On $\R^{d+1}$ write $V(t)=e^{it\sqrt{-\Delta_{x,y}}}$.
Fourier inversion in $y$ gives the exact identity
\begin{align}
 V(t)F(x,y)
 &= e^{i\mu y}a_{t,y}(D)e^{it\omega_\mu(D)}h(x),\label{eq:lift}\\
 a_{t,y}(\xi)
 &=\int \kappa(\eta)
       e^{i y\eta/N+it[\omega_{\mu+\eta/N}(\xi)-\omega_\mu(\xi)]}\,d\eta .
 \notag
\end{align}
Here $\omega_b$ has the same definition for signed $b$.
Let $\widetilde\chi$ be another smooth annular cutoff equal to one
on $\operatorname{supp}\chi$. On its support the derivatives
$\partial_b\partial_\xi^\alpha\omega_b(\xi)$ are bounded uniformly
in $b\in\R$. It follows that for $|t|,|y|\le N$ and every fixed
integer $M$,
\[
 \|(\,a_{t,y}-1\,)\widetilde\chi\|_{C^M}\le C_M\delta.
\]
Indeed, all $\xi$ derivatives through order $M$ of the exponent's
real phase are $O(\delta)$, including the term $y\eta/N$ at order
zero. Taking $M>d+1$, the inverse transform of the displayed symbol
has $L^1$ norm at most $C\delta$. Fix $\delta$ so that $C\delta<1/2$.
Equation \eqref{eq:lift} now implies
\[
 \|S_\mu g(\cdot,t)\|_p\le2\|V(t)F(\cdot,y)\|_p,
 \qquad |t|,|y|\le N .
\]
In particular,
\begin{equation}\label{eq:recover}
 (2N)^{1/p_c}\|S_\mu g\|_{L^{p_c}([-N,N]\times\R^d)}
 \le 2\|V(t)F\|_{L^{p_c}([-N,N]\times\R^{d+1})}.
\end{equation}

In dimension $d+1$ the critical exponent for the Euclidean wave
estimate is precisely $p_c$. We apply the estimate with loss
$\eta>0$ from \cite{OpenAI}. If $\widehat{G}$ is supported in a
ball of radius $B$, spatial and temporal dilation on
$[r,2r]$ and a dyadic decomposition give
\[
 \|V(t)G\|_{L^{p_c}([r,2r]\times\R^{d+1})}
 \lesssim_\eta r^{1/p_c}(1+rB)^\eta\|G\|_{p_c}.
\]
Conjugation gives the same estimate for negative times. Summing
the $p_c$th powers for $r=2^{-j-1}N$, $j\ge0$, shows that on
$[-N,N]$ the bound is $C_\eta N^{1/p_c}(1+NB)^\eta\|G\|_{p_c}$.
For the above $F$ we have $B\lesssim1+\mu$ and
$\|F\|_{p_c}=N^{1/p_c}\|\psi\|_{p_c}\|h\|_{p_c}$.
Since $\mu\le N$, taking $\eta=\varepsilon/2$ in
\eqref{eq:recover} proves \eqref{eq:kg} at $p_c$.
This finishes the proof of \eqref{eq:kg}.

After undoing the dilation, \eqref{eq:kg} gives the
constant-mass estimate on a fixed time interval with
power $N^{\sigma(p)+\varepsilon}$. Apply the forward
annular comparison in Appendix~\ref{sec:reverse} to the
cosine. Sum the dyadic pieces using Minkowski's inequality
and choose $\varepsilon<s-\sigma(p)$. The low block is
bounded by the local energy argument in Section~\ref{sec:large-p}.
This proves the strict estimate in Theorem~\ref{thm:upper}
for $p>2$ and the cosine on each fixed slab.
The half-wave follows by the temporal projection argument in Section~\ref{sec:large-p}.
The $p=2$, $s=0$ statement follows from the spectral theorem.

\subsection{Elliptic estimates}\label{sec:elliptic}

We first prove the annular estimate for $p>p_*$.
Write $a=1/2-1/p$. We use the elliptic estimate of Rogers and
Seeger \cite[Proposition 3.1]{RogSeeg} in the form
\[
 \|e^{it\varphi(D)}\chi_1(D)g\|_{L^p([-R,R]\times\R^d)}
 \lesssim (1+R)^{da}\|g\|_p,\qquad p>p_* .
\]
It is uniform on phase families with bounded derivatives and
uniformly positive Hessian on a fixed neighbourhood of
$\operatorname{supp}\chi_1$. This follows from the small-patch
normalization in their proof; a finite number of derivatives
and the two Hessian bounds suffice. The estimate is unchanged
by adding an affine function to $\varphi$.

For $\mu\ge1$, use $\varphi=\mu(\omega_\mu-\mu)$ and
$t'=t/\mu$. Its radial and tangential Hessian eigenvalues are
$\mu^3/(|\xi|^2+\mu^2)^{3/2}$ and
$\mu/(|\xi|^2+\mu^2)^{1/2}$. Its derivatives are bounded
on the fixed annulus. For $1\le\mu\le N$, the bound is
\[
 \mu^{1/p}(N/\mu)^{da}=N^{da}\mu^{-s_p}\le N^{da}.
\]
If $\mu>N$, the fixed-time kernel bound in the preceding section
suffices.

Let $0\le\mu<1$ and $\delta=\max\{\mu,N^{-1/2}\}$. It suffices to
prove the estimate for $p_*<p\le2(d+1)/(d-1)$: above this range,
interpolate with the $N^{d/2}$ bound at $p=\infty$.
The graph of $\omega_\mu$ lies within $O(\delta^2)$ of the cone.
Take $\eta\in\mathcal S(\R)$ with compact Fourier support and
$|\eta|\ge1$ on $[-1,1]$. The spacetime Fourier transform of
$\eta(t/N)S_\mu g$ is supported in that cone neighbourhood.
Cone $\ell^2$ decoupling \cite{BD}, in its global form, gives
\begin{equation}\label{eq:cap}
 \|S_\mu g\|_{L^p([-N,N]\times\R^d)}
 \lesssim_\epsilon \delta^{-(d-1)a-2\epsilon}
 \Big(\sum_\theta\|\eta(t/N)S_{\mu,\theta}g\|_p^p\Big)^{1/p}.
\end{equation}
Here $\theta$ are smooth angular sectors of aperture $\delta$,
and $S_{\mu,\theta}$ are the corresponding parts of $S_\mu$.
One obtains the global decoupling bound by tiling with balls
of radius $\delta^{-2}$ and summing the $p$th powers, using
Minkowski in $\ell^{p/2}$ and the bounded sum of weights;
see the cone decoupling used in \cite[Proposition 6.6]{Schippa}.
The additional factor $\delta^{-(d-1)a}$ converts $\ell^2$
to $\ell^p$.

Rotate a sector to the first coordinate axis and set
$\xi=(u,\delta v)$. On the transformed support
$u\sim1$, $|v|\lesssim1$. After a spatial shear and the
time dilation $t'=\delta^2t$, the phase is
\[
 \Phi_{\mu,\delta}(u,v)
 =\frac{|v|^2+(\mu/\delta)^2}
        {\sqrt{u^2+\delta^2|v|^2+\mu^2}+u}.
\]
For $\delta=\mu$, its limit at zero is $(1+|v|^2)/(2u)$.
Its Hessian has positive Schur complement $1/u^3$ relative
to the $v$ block $I/u$. For $\mu$ bounded away from zero,
positivity follows from the original Hessian by a change of
variables. Thus the whole family on the transformed support
is uniformly elliptic, with bounded derivatives. We may insert
a fixed smooth cutoff in the transformed coordinates equal to
one on the sector, after projecting the input with the sector
multiplier $P_\theta$. The elliptic estimate on $|t|\le LN$,
$L\ge1$, gives
\[
 \|S_{\mu,\theta}g\|_{L^p([-LN,LN]\times\R^d)}
 \lesssim \delta^{-2/p}(LN\delta^2)^{da}\|P_\theta g\|_p .
\]
The spatial change of variables cancels between the input and
output norms. For $\delta=N^{-1/2}$ and $\mu<\delta$, all
derivatives of the new phase on the transformed support are
bounded, and $|t'|\le L$. The smooth multiplier kernel bound
and integration over $t'$ give the same estimate with a fixed
polynomial in $L$ in place of $L^{da}$, since $N\delta^2=1$.
Consequently both estimates hold with the weight $\eta(t/N)$
and with $L$ omitted, by rapid decay. The sector projections
have uniformly bounded $L^\infty$ norms by the same coordinate
change and integration by parts. Bounded overlap at $L^2$
and interpolation give
$\|\{\|P_\theta g\|_p\}_\theta\|_{\ell^p}\lesssim\|g\|_p$.
Combining with \eqref{eq:cap} gives the factor
\[
 N^{da}\delta^{2s_p-(d-1)a-2\epsilon}.
\]
The exponent of $\delta$ is positive for $\epsilon$ small:
$2s_p-(d-1)a=(d+1)a-2/p>0$ precisely for $p>p_*$.
This proves the desired $N^{da}$ bound, uniformly in $\mu$.

\subsection{Critical annular estimates}\label{sec:logs}

Let $p_c<p<p_1$ with $p_*<p_1<2(d+1)/(d-1)$ and
$1/p=(1-\theta)/p_c+\theta/p_1$. Set
$L_N=\log(2+N)$ and $\beta=2(1-\theta)/p_c$.
Uniformly in $\mu\ge0$,
\begin{equation}\label{eq:log-kg}
 \|S_\mu g\|_{L^p([-N,N]\times\R^d)}
 \lesssim_p N^{d(1/2-1/p)}L_N^\beta\|g\|_p .
\end{equation}
At $p=p_c$ the same statement holds with $\beta=2/p_c$.
In fact, for $p>p_c$ the logarithmic factor can be removed
if $\mu\le L_N^{-A}$ or $\mu\ge L_N^A$, for a sufficiently
large fixed $A=A(d,p,p_1)$.

For the critical estimate, use the exact lifting
\eqref{eq:lift}--\eqref{eq:recover} with
Theorem B in dimension $d+1$. The Fourier support of $F$ lies
in a fixed-ratio annulus of radius $B\sim 1+\mu$.
On $[r,2r]$ the bound is
$Cr^{1/p_c}[\log(2+rB)]^{2/p_c}\|F\|_{p_c}$ by dilation.
For $rB\lesssim1$ use the rescaled smooth annular kernel
estimate. Sum over dyadic time intervals as in Section~\ref{sec:lift}.
When $\mu\le N$, $\log(2+NB)\lesssim L_N$; larger masses
are covered by the fixed-time kernel estimate. Interpolation
with the exact estimate at $p_1$ yields \eqref{eq:log-kg}.

For the last assertion retain the gain at $p_1$ from Section~\ref{sec:elliptic}.
For some $b_1>0$, the gains on the right side at $p_1$ are
\[
 \max(\mu,N^{-1/2})^{b_1}\quad(0\le\mu\le1),
 \qquad \min(\mu,N)^{-s_{p_1}}\quad(\mu\ge1).
\] After interpolation they occur to the
power $\theta$, so either dominates $L_N^\beta$ under the
stated restriction on $\mu$ if $A$ is large enough. These estimates are for a single annulus.

\subsection{Exact annular estimates}\label{sec:remove}

We prove the single-band estimate
\begin{equation}\label{eq:all-mass-exact}
 \|S_\mu g\|_{L^p([-R,R]\times\R^d)}
 \lesssim_p R^{d(1/2-1/p)}\|g\|_p,
 \qquad p>p_c,\quad R\ge2,\quad \mu\ge0.
\end{equation}
It suffices to consider $p\le p_*$ and positive dyadic time
slabs $[R,2R]$. We first treat $0<\mu\le1$. Fix $p_1>p_*$ as
in Section~\ref{sec:logs}. The interpolation used there gives
the additional factor $\mu^{b(q)}$ in \eqref{eq:log-kg} for
$p_c<q<p_1$ and $\mu^2R\ge1$, with $b(q)>0$ continuous in $q$.
For $\mu\le[\log(2+R)]^{-A}$ the result already follows from
Section~\ref{sec:logs}. In what follows we may assume
\begin{equation}\label{eq:mu-window}
 [\log(2+R)]^{-A}\le \mu\le1 .
\end{equation}

Let $\mathcal Q_R$ be the grid of cubes of side $R$. For $Q\in\mathcal Q_R$, restrict the input to $CQ$. Outside $CQ$, nonstationary phase gives
\[
 |K_\mu(t,x-y)|\lesssim_M(1+|x-y|)^{-M},
 \quad |t|\le2R,\quad x\in Q,\quad y\notin CQ.
\]
The far terms are controlled by Young's inequality; the cubes $CQ$ have bounded overlap. Write $z=(x,t)$ after division of the coordinates by $R$ and translation of the spatial center. Thus $x,y$ range over fixed bounded sets, $1\le t\le2$, and $X=Rz$. Define
\[
 F_R f(X)=\int R^{d/2}K_\mu(Rt,R(x-y))f(y)\,dy,
 \qquad K_\mu(\tau,\cdot)=\mathcal F^{-1}(e^{i\tau\omega_\mu}\chi).
\]
The original output equals $R^{d/2}F_R f$ after this rescaling, while the original input norm equals $R^{d/p}\|f\|_p$.
It suffices to prove $\|F_Rf\|_{L^p_X}\lesssim\|f\|_p$.

Put $P=2+\mu^{-1}$. On the region where the stationary
frequency belongs to an enlargement of the annulus,
\[
 \rho=\sqrt{t^2-|x-y|^2},\qquad
 \phi_\mu(z,y)=\mu\rho,\qquad
 \xi_*(z,y)=-\frac{\mu(x-y)}{\rho}.
\]
On the stationary collar, $\rho\sim\mu$. Insert a smooth cutoff in $\xi_*$ equal to one on a neighborhood of $\operatorname{supp}\chi$. The normalized kernel there is $e^{iR\phi_\mu(z,y)}a_R(z,y)$, with the spatial cutoffs included. On the complementary region, including the spacelike side,
\[
 |\nabla_\xi((x-y)\cdot\xi+t\omega_\mu(\xi))|
 \gtrsim\mu^2,
 \qquad
 \partial_X^\alpha K_{\mathrm{far}}=O_{L,\alpha}(R^{-L}P^{C_{L,\alpha}}).
\]
The first bound follows from the radial Hessian eigenvalue $\mu^2/\omega_\mu^3$ on the enlarged annulus; repeated integration by parts gives the second.

The amplitude and its derivatives in $(z,y)$ are bounded by
powers of $P$, uniformly for $R$ above a sufficiently large
power of $P$ (for each prescribed number of derivatives).
More precisely,
\begin{equation}\label{eq:stationary-amp}
 |a_R|\lesssim P,\qquad
 a_R(z,y)=c_d(\det(tD^2\omega_\mu(\xi_*)))^{-1/2}
                        \chi(\xi_*)+O(R^{-1}P^{C_0}),
\end{equation}
where the stationary and spatial cutoffs equal one. The expansion also holds in each fixed $C^k$ norm with the cutoffs included. Indeed,
\[
 \det D^2\omega_\mu=\frac{\mu^2}{\omega_\mu^{d+2}},\qquad
 \|(D^2\omega_\mu)^{-1}\|\lesssim\mu^{-2}.
\]
On a ball of radius $\mu^C$ about $\xi_*$, the Morse change of variables and its fixed-order derivatives cost powers of $\mu^{-1}$; off this ball $|\nabla_\xi((x-y)\cdot\xi+t\omega_\mu(\xi))|\gtrsim\mu^{C'}$, so integration by parts applies. In particular, for an enlarged frequency cutoff equal to one throughout the original collar and $R\ge P^{C_*}$,
\[
 |a_R^1|\gtrsim P,\qquad
 \|a_R^1\|_{C^k}+\|a_R\|_{C^k}\lesssim_k P^{C_k}.
\]
The exponents depend only on the fixed cutoffs and the number of derivatives.

Write $F_R$ for the normalized operator with amplitude $a_R$.
The global estimate and its derivative versions, for $q$ in
a compact interval in $(p_c,p_1)$, are
\begin{equation}\label{eq:normalized-log}
 \|\partial_X^\alpha F_R f\|_q
 \lesssim_q \mu^{b(q)}[\log(2+R)]^B\|f\|_q .
\end{equation}
Each derivative in $X$ multiplies the original Fourier symbol by a monomial in $(\xi,\omega_\mu)$; fixed cutoffs have derivatives $O(R^{-1})$ or smaller. Thus \eqref{eq:normalized-log} is uniform under the enlarged frequency cutoff and on fixed bounded ranges of $(x,t)$ for $R\ge P^{C_*}$. The discarded kernels are negligible by \eqref{eq:mu-window}.

We next record the local bound, for $1\le S\le\sqrt R/P^D$,
where $D$ is a sufficiently large constant:
\begin{equation}\label{eq:small-ball-log}
 \|\partial_X^\alpha F_R f\|_{L^q(B(X_0,S))}
 \lesssim \mu^{b(q)}[\log(2+PS)]^B\|f\|_q .
\end{equation}
We give details because the logarithm in this step depends on
$S$, not on $R$. Put $z_0=X_0/R$ and $X=X_0+u$. On the ball,
\[
 R\phi_\mu(z_0+u/R,y)
 =R\phi_\mu(z_0,y)+u\cdot\partial_z\phi_\mu(z_0,y)+E_R(u,y).
\]
Put $u=Sw$. On a fixed enlarged ball,
\[
 \|E_R(S\cdot,y)\|_{C^k}\lesssim P^{C_k}S^2/R,
 \qquad
 \|\partial_w^\alpha a_R(z_0+Sw/R,y)\|_\infty
 \lesssim (S/R)^{|\alpha|}P^{C_\alpha}.
\]
The support in $y$ lies in a slightly enlarged stationary collar at $z_0$; choose $\psi_0=1$ there with $\|\psi_0\|_{C^k}\lesssim P^{C_k}$. For a fixed smooth $w$-cutoff $\zeta$, expand
\[
 \zeta(w)a_R(z_0+Sw/R,y)e^{iE_R(Sw,y)}
 =\sum_{\ell\in\mathbb Z^{d+1}}c_\ell(y)e^{ic\ell\cdot w},
 \qquad \sum_\ell\|c_\ell\|_\infty\lesssim P.
\]
Here choose $D$ large in $S\le\sqrt R/P^D$. For derivatives in $X$, the first phase derivatives are $(\xi_*,\omega_\mu(\xi_*))=O(1)$ and higher derivatives cost $R^{-1}P^{C_k}$. It suffices to bound
\[
 P\int e^{iu\cdot\partial_z\phi_\mu(z_0,y)}h(y)\,dy
 \quad (|u|\le S),\qquad \operatorname{supp}h\subset\operatorname{supp}\psi_0.
\]

Take $R'\sim P^{D'}(1+S)^2$ with $D'$ large. For the enlarged frequency cutoff,
\[
 \frac{P e^{-iE_{R'}(Sw,y)}}{a_{R'}^1(z_0+Sw/R',y)}\zeta(w)
 =\sum_\ell d_\ell(y)e^{ic\ell\cdot w},
 \qquad \sum_\ell\|d_\ell\|_\infty\lesssim1.
\]
Indeed $|a_{R'}^1|\gtrsim P$ and its positive-order $w$ derivatives are $O((S/R')^{|\alpha|}P^{C_\alpha})$. Apply $F_{R'}^1$ at $R'z_0+u$ to $e^{-iR'\phi_\mu(z_0,y)}d_\ell(y)h(y)$. Summing the estimates \eqref{eq:normalized-log}, and using
\[
 \log(2+R')\lesssim\log(2+PS),
\]
gives \eqref{eq:small-ball-log}. No restriction estimate for the frozen surface is used.

We use a sparse-ball argument, in the form of the proof
of \cite[Lemma~12.4]{GHI}, with the separation allowed to
depend on $P$. Suppose $K$ balls of radius $S$ in the range
of \eqref{eq:small-ball-log} have centers $X_j$ satisfying
\[
 |X_i-X_j|\ge (P S K)^{C_1},\qquad i\ne j .
\]
Then the bound \eqref{eq:small-ball-log} holds on their union,
with the same right hand side. Here and below balls may be
enlarged by a fixed factor if the upper bound for $S$ is
reduced by that factor. To verify the sparse estimate, let
$\phi_j(y)=\phi_\mu(X_j/R,y)$, use the collar cutoffs $\psi_j$
from the proof above, and put
\[
 P_j f=\eta_1(D_y/L_0)(e^{iR\phi_j}\psi_j f),\qquad
 L_0=(P S K)^{C_2}.
\]
Here $\eta_1\in C_c^\infty$ equals one on the unit ball. Extend the phases smoothly outside the collars with derivatives bounded by powers of $P$. If $X\in B(X_j,S)$, then
\[
 \big|\nabla_y R(\phi_\mu(X/R,y)-\phi_j(y))\big|
 \lesssim P^{C_*}S.
\]
Integration by parts in the Fourier transform in $y$ of
$a_R(X/R,y)e^{iR(\phi_\mu(X/R,y)-\phi_j(y))}$ at $|\zeta|\ge L_0$ gives
\[
 \sup_{B(X_j,S)}
 |\partial_X^\alpha(F_R f-F_R(e^{-iR\phi_j}P_j f))|
 \lesssim_{M,\alpha}(PSK)^{-M}\|f\|_q.
\]
Choose $C_2$ large for the fixed derivatives and $M$.

We claim $\sum_j\|P_j f\|_q^q\lesssim\|f\|_q^q$ for $q\ge2$.
It suffices to check $q=2$ and $q=\infty$. The latter follows
by Young's inequality. For the former use duality and
expand the square. In the cross terms the frequency variable
$\zeta$ dual to $y$ satisfies $|\zeta|\le C L_0$; the relevant
Fourier kernel is that of
$e^{iR(\phi_i-\phi_j)}\psi_i\overline{\psi_j}$.
It is bounded on these frequencies by
\[
 C P^{C_3}|X_i-X_j|^{-d/2}.
\]
Here is a direct verification. Let $u_i=\partial_y\phi_i$,
write $t_i$ for the time coordinate of $X_i/R$, and let
$z_i=X_i/R$. On the common collar
\[
 (x_i-y)/t_i=u_i/\sqrt{\mu^2+|u_i|^2},\qquad
 D_y^2\phi_i=-t_i^{-1}\sqrt{\mu^2+|u_i|^2}
                       (I+\mu^{-2}u_i u_i^{\mathsf T}).
\]
For $|\zeta|\le CL_0$ the separation ensures $|\zeta|/R\ll P^{-C_4}|z_i-z_j|$. Choose $C_4$ large. On the common collar either
\[
 \begin{aligned}
 |u_i-u_j|&\ge P^{-C_4}|z_i-z_j|,\
 \text{or}\quad |t_i-t_j|&\sim |z_i-z_j|,\\
 |\lambda_\ell(D_y^2\phi_i-D_y^2\phi_j)|&\gtrsim |z_i-z_j|
 \quad(1\le\ell\le d),
 \end{aligned}
\]
where $\lambda_\ell$ denotes an eigenvalue. In the second case the difference is definite. Its higher derivatives are $O(P^{C_\alpha}|z_i-z_j|)$: the segment between the two $z$'s stays in $|(x-y)/t|\le1-c\mu^2$ for each common $y$. Subdivide smoothly into these regimes and use integration by parts or stationary phase, respectively. The dual square is bounded by
\[
 C\sum_j\|h_j\|_2^2+
 CP^{C_3} L_0^d\sum_{i\ne j}|X_i-X_j|^{-d/2}\|h_i\|_2\|h_j\|_2
 \lesssim\sum_j\|h_j\|_2^2
\]
for $C_1$ sufficiently large after $C_2$. Interpolation with $q=\infty$ gives $\sum_j\|P_j f\|_q^q\lesssim\|f\|_q^q$. Apply \eqref{eq:small-ball-log} to $e^{-iR\phi_j}P_j f$ and sum in $\ell^q$; the errors cost $O((PSK)^{-M})$ and are absorbed by $\mu^{b(q)}$. This also proves the derivative bounds.

We finish by a level set argument. By local Sobolev embedding
on unit balls, the derivative versions of the preceding
bounds imply the same inequalities for samples on
$\mathbb Z^{d+1}+\tau$, uniformly in $\tau\in[0,1]^{d+1}$.
For sparse families take the derivative estimates on fixed
enlargements of the balls. Normalize $\|f\|_p=1$, fix
$q\in(p_c,p)$ close to $p$, and let $M$ be the number of
sample points at which $|F_R f|>\alpha$. The compact input
support gives $\|f\|_q\lesssim1$. By \eqref{eq:normalized-log},
\[
 \alpha M^{1/q}\lesssim [\log(2+R)]^B .
\]
For $\alpha\le R^{-\gamma}$ this bound gives a uniformly
bounded contribution to the $\ell^p$ norm after integrating
$\alpha^{p-1}M$. For $\alpha>R^{-\gamma}$ it gives
$M\lesssim R^{q\gamma}[\log(2+R)]^{Bq}$.

Cover the $M$ points by unit balls. At radius $S_j$ join centers at distance at most $(PS_jM)^{C_1}$. Set $m_0=\lceil M^{1/k}\rceil$. Remove each vertex having at least $m_0$ remaining neighbors together with its neighbors; cover their balls by one ball of radius
\[
 S_{j+1}=2(PS_jM)^{C_1},\qquad S_0=1.
\]
The residual graph has degree $<m_0$ and admits $m_0$ colors, each a sparse family. The new ball count decreases by a factor $m_0$ at each step. Thus there are at most $k$ stages, at most $km_0+1$ sparse families, and $S_j\le(2PM)^{C_k}$. Since $P\lesssim[\log(2+R)]^A$,
\[
 M\lesssim R^{q\gamma}[\log(2+R)]^{Bq}
 \quad\Longrightarrow\quad
 (2PM)^{C_k}\le \sqrt R/P^D
\]
for $\gamma>0$ small after $k$ and $R$ large (bounded $R$ is harmless). The sparse estimate now gives
\[
 \alpha^q M\lesssim M^{1/k}\mu^{qb(q)}[\log(2+PM)]^{Bq},
 \qquad
 \alpha M^{(1-1/k)/q}\lesssim\mu^{b(q)}[\log(2+PM)]^B.
\]

Choose $\epsilon>0$ and put $1/r=(1-1/k)/q-\epsilon$. Since $[\log(2+PM)]^B\lesssim_\epsilon P^\epsilon M^\epsilon$, and $P\lesssim\mu^{-1}$,
\[
 \alpha M^{1/r}\lesssim\mu^{b(q)/2}\qquad (\epsilon<b(q)/2).
\]
By \eqref{eq:stationary-amp}, $|F_Rf|\lesssim P$. Choose $q$ close to $p$, then $k$ large and $\epsilon$ small, so $r<p$ and $p-r<rb(q)/2$. The high-level integral is bounded by
\[
 \int_{R^{-\gamma}}^{CP}\alpha^{p-r-1}\mu^{rb(q)/2}\,d\alpha
 \lesssim \mu^{rb(q)/2}P^{p-r}\lesssim 1.
\]
The low-level integral is uniformly bounded as above. Integration in the lattice shift gives the desired $L^p_X$ bound for $0<\mu\le1$.

For $\mu\ge1$ write $t=\mu\tau$ and remove the scalar phase.
The resulting dispersion relation is
$\varphi_\mu(\xi)=\mu(\omega_\mu(\xi)-\mu)$. On an enlarged
unit annulus it is a uniform elliptic family, extending
smoothly to $|\xi|^2/2$ as $\mu\to\infty$. On a time slab of
length $L\ge2$ its critical norm at $p_c$ is bounded by
$C L^{1/p_c}[\log(2+L)]^{2/p_c}$, uniformly in $\mu$.
For $\mu\le \sqrt L$ this follows from the lifted critical
estimate at scale $\mu L$, since $s_{p_c}=0$.
For $\mu>\sqrt L$, use
$\varphi_\mu(\xi)=|\xi|^2/2+O_{C^k}(\mu^{-2})$ and expand the
bounded oscillatory correction in a Fourier series on the
annulus. Apply the critical logarithmic Schr\"odinger bound
in \cite[Corollary~12.1]{OpenAI}. Interpolation with the
uniform $L^\infty$ bound gives the corresponding global
logarithmic bound for every $q>p_c$ with power $L^{d(1/2-1/q)}$.

The preceding sparse argument applies to this elliptic family
with $P$ fixed and $\mu^{b(q)}$ replaced by $1$.
Indeed stationary phase and the local argument are uniform
for the Legendre phase $\phi(z,y)$, since the Hessian bounds
are uniform. For the off-diagonal bound one may subdivide
the fixed output and input supports into a finite number
of small boxes. On each such box the mixed Hessian has rank
$d$ and the surface $y\mapsto\partial_z\phi(z,y)$ is the
graph of $\varphi_\mu$ in the stationary-frequency coordinates.
Its second fundamental form is definite with uniform bounds.
Consequently the phase difference for $z_i,z_j$ satisfies
the gradient-or-Hessian alternative used above: to first order
it is $(z_i-z_j)\cdot\partial_z\phi(z_i,y)$, with relative
error bounded by the diameter of the output box. If the
direction of $z_i-z_j$ is near the normal, use the definite
Hessian; otherwise use the gradient. This is also the
argument for the cross terms in \cite[Lemma~12.4]{GHI}.
The high level integral now ends at a fixed constant instead
of $P$. We obtain the exact bound $C L^{d(1/2-1/p)}$.
Returning to original time, use $L=R/\mu$ for $\mu\le R/2$;
the bound is $C R^{d(1/2-1/p)}\mu^{-s_p}$.
For $\mu>R/2$ the demodulated fixed-time multiplier has uniformly
bounded kernel $L^1$ norm on $[-R,R]$ since $|t|/\mu\le2$.
This gives $C R^{1/p}\le C R^{d(1/2-1/p)}$.
Together with the small-mass result and dyadic summation in
time, this proves \eqref{eq:all-mass-exact}.

\subsection{Summation}\label{sec:large-p}

Using the uniform annular estimate \eqref{eq:all-mass-exact}, we sum the annuli. Let $D_0=d+1$ and $N_j=2^j$.
Choose a Schwartz function $\eta$ with compact Fourier support
and bounded below on the fixed time interval under consideration.
For a physical mass $m\ge0$, a fixed $b\in\R^d$, and $j\ge1$, put
\[
 U_j g(x,t)=N_j^{-d/2}\eta(t)
    [e^{it(\omega_m(D)-m)}\chi(D/N_j)g](x+b/N_j).
\]
The preceding scalar estimate, after dilation on each interval
$|t|\le L$, $L\ge1$, gives
\begin{equation}\label{eq:scalar-end}
 \|U_jg\|_{L^r(\R^{D_0})}\lesssim_r
 N_j^{-D_0/r}\|g\|_{L^r(\R^d)},\qquad r>p_c .
\end{equation}
Without $\eta$, the bound on $|t|\le L$ has the additional
factor $L^{d(1/2-1/r)}$. We prove
\begin{equation}\label{eq:sum-end}
 \left\|\sum_j N_j^{D_0/p}|U_jg_j|\right\|_{L^p(\R^{D_0})}
 \lesssim_{p,\gamma} (1+|b|)^\gamma
 \left(\sum_j\|g_j\|_p^p\right)^{1/p}.
\end{equation}
Here $\gamma>0$ is arbitrary. This is a sharp-function argument of the type in \cite{PRS}.
Here the input is on $\R^d$ and the output is on $\R^{d+1}$,
so we give the details.

Let $Q$ be a spacetime cube of side $\ell$ and centre $(x_Q,t_Q)$.
For $\ell\le1$, split the input into a ball about $x_Q$ of
radius $C(1+|b|+|t_Q|)$ and its complement. On the ball, apply
H\"older and the scalar estimate without $\eta$ on
$|t|\le 2+|t_Q|$, bounding $\eta$ on $Q$ by
$C_M(1+|t_Q|)^{-M}$. On the complement, integration by parts
in the normalized frequency gives an $L^1$ kernel tail
$O_A(N_j^{-A})$ for each $A$. Indeed
$|\nabla_\xi\omega_m|\le1$ and, in normalized variables, all
derivatives of positive order of $N_j^{-1}\omega_m(N_j\xi)$
are bounded on the fixed annulus. The phase gradient is
therefore at least a fixed multiple of $N_j|x_Q-y|$ outside the
chosen ball; integrations give an integrable power of
$|x_Q-y|$. Taking $M$ large yields
\[
 \dashint_Q |U_jg|
 \lesssim (1+|b|)^{d/p}(N_j\ell)^{-D_0/p}\|g\|_\infty
             +C_A N_j^{-A}\|g\|_\infty\qquad(\ell\le1).
\]
For $\ell\ge1$, divide into cubes with sides comparable to one
and use the same bound there. In particular, with
$L_Q=\min\{0,\lfloor\log_2\ell\rfloor\}$, when $j+L_Q\ge0$,
\begin{equation}\label{eq:high-avg}
 \dashint_Q |U_jg|
 \lesssim (1+|b|)^{d/p} 2^{-(j+L_Q)D_0/p}\|g\|_\infty .
\end{equation}

The spacetime Fourier support of $U_jg$ lies in a ball of
radius $C N_j$, since $|\omega_m(\xi)-m|\le|\xi|$.
If $j+L_Q<0$, a smooth reproducing kernel on this ball and
the mean value theorem give, for $X\in Q$,
\[
 \dashint_Q\dashint_Q |U_jg(Y)-U_jg(Z)|\,dYdZ
 \lesssim 2^{j+L_Q}\mathcal M(U_jg)(X).
\]
Here $\mathcal M$ is the spacetime Hardy--Littlewood maximal
operator. The same reproducing kernel bounds the gradient
inside $Q$ by $C N_j\mathcal M(U_jg)(X)$ when $N_j\ell\lesssim1$.
For finite sequences, apply the Fefferman--Stein inequality \cite{FS}
to $\sum_j N_j^{D_0/p}|U_jg_j|$. In its sharp function, the
part with $j+L_Q<0$ is bounded by the right hand side of
\eqref{eq:sum-end} using H\"older in $j$, the maximal bound and
\eqref{eq:scalar-end}.

For the other part choose a measurable cube $Q(X)$ in the
sharp-function supremum. Group terms by $n=j+L_{Q(X)}\ge0$,
and fix $n$. Linearize the absolute value in
$\dashint_{Q(X)}|U_jg_j|$, using a measurable multiplier of
modulus at most one. For the resulting linear operator,
multiply its $j$th averages by $2^{jD_0/r}$, where $p_c<r<p$ is chosen so close to $p$ that
$(d/p)(1-r/p)\le\gamma$.
The $L^r$ norm is bounded by $C_r(\sum_j\|g_j\|_r^r)^{1/r}$,
since it is dominated by
$\mathcal M((\sum_j|2^{jD_0/r}U_jg_j|^r)^{1/r})$.
With weight $1$, its $L^\infty$ norm is at most
$C(1+|b|)^{d/p}2^{-nD_0/p}\sup_j\|g_j\|_\infty$ by
\eqref{eq:high-avg}. Interpolation, using the analytic
weights $2^{jD_0(1-z)/r}$ at $z=1-r/p$, bounds the desired
weighted operator on $L^p$ with factor
$C(1+|b|)^{(d/p)(1-r/p)}2^{-n(D_0/p)(1-r/p)}$. This is summable in $n$.
All bounds are uniform in $Q(X)$ and in the linearization.
This proves \eqref{eq:sum-end} by monotone convergence.

We apply \eqref{eq:sum-end} to the local Hermite parametrix.
Work first with the cosine and $|t|\le T$, for any fixed $T$.
By finite propagation, on a unit cube about $x_0$ we may replace
$f$ by $g=\zeta_{x_0}f$, where $\zeta_{x_0}$
is one on the backward domains of dependence in this slab.
Use ordinary Fourier pieces $g_j=P_jg$, $N_j=2^j$.
The construction in Appendix~\ref{sec:reverse} applies on
any fixed time slab. It gives two phases
$x\cdot\xi\pm t\omega_m(\xi)$, $m=|x_0|$, with amplitudes
whose derivatives through order $d+1$ in $\xi/N_j$ are
bounded independently of $m,j$. On the output cube the
remainder is bounded by $C_{T,L}N_j^{-L}\|g_j\|_p$ for
any fixed $L$. Expand the two amplitudes in Fourier series
in $\xi/N_j$, after inserting a cutoff equal to one on
$\operatorname{supp}\widehat g_j$. The resulting
coefficients $c_{j,\pm,b}(x,t)$ satisfy
\[
 \sup_{x,t}|c_{j,\pm,b}(x,t)|\lesssim (1+|b|)^{-d-1}
\]
(absorbing the fixed Fourier period into the
shift $b/N_j$). Thus on this cube the sum of the main terms
is bounded in norm by
\[
 C\sum_b(1+|b|)^{-d-1}
 \Big\|\sum_j
       |e^{\pm it\omega_{|x_0|}(D)}\chi(D/N_j)g_j(x+b/N_j)|
 \Big\|_{L^p([-T,T]\times\R^d)},
\]
with a sum over the two signs. In \eqref{eq:sum-end} fix
$0<\gamma<1$ for summability in $b$ and take
$g_j$ there to be $N_j^{s_p}P_jg$, and choose $\eta$ bounded
below on $[-T,T]$. Demodulation by $e^{\mp it|x_0|}$ does not
change the modulus. Since $s_p+D_0/p=d/2$, this gives
\[
 \|\text{main terms}\|_{L^p([-T,T]\times Q_{x_0})}
 \lesssim \left(\sum_j N_j^{ps_p}\|P_jg\|_p^p\right)^{1/p}.
\]
The remainders sum by H\"older's inequality in $j$.
This is the high-frequency part of the local $B^{s_p}_{p,p}$
bound.

For the finitely many low Euclidean frequencies the needed
local bound is uniform in $x_0$. Indeed, set $m=|x_0|$ and
replace the potential by $m^2+W(x)$, where $W$ is the difference
$|x|^2-m^2$ smoothly cut off in a fixed larger neighbourhood
of the cube, and cut the low frequency input off in the same
neighbourhood, with both cutoffs equal to one on the required
domains of dependence. The derivatives of $W$ through any fixed
order are $O_T(1+m)$. Duhamel with the constant-mass cosine
gives, in $H^k(\R^d)$ for an integer $k>d/2$, a uniform bound
by the $H^k$ norm of the cut-off input. For the integral term,
the sine propagator divided by $\omega_m(D)$ has operator norm
on $H^k$ at most $\min(T,m^{-1})$ (with $m^{-1}=\infty$ at
zero). Multiplication by $W$ costs $O_T(1+m)$, so Gr\"onwall
applies uniformly. Sobolev embedding on the output and the
fixed frequency cutoff on the input bound the low contribution
by $C_T\|g\|_p$. The bound for the cut-off input in $H^k$
follows by derivative estimates for the fixed Fourier
multiplier and the fixed volume of the cutoff.

Finally sum the $p$th powers over a lattice of disjoint unit
cubes. For an integer $M>s_p$, localization by the cutoffs
$\zeta_{x_0}$ is bounded from $W^{k,p}$ to
$\ell^p(W^{k,p})$ for $k=0,M$, by bounded overlap and the
product rule. Real interpolation with parameters $s_p/M,p$
gives
\[
 \sum_{x_0}\|\zeta_{x_0}f\|_{B^{s_p}_{p,p}}^p
 \lesssim \|f\|_{B^{s_p}_{p,p}}^p .
\]
In this interpolation the equivalent $p$-sum version of
the $K$-functional commutes with the outer $\ell^p$ norm.
The low-frequency estimate is included since $s_p>0$ implies
$B^{s_p}_{p,p}\subset L^p$. This proves the cosine bound
on every fixed slab. The inclusion
$L_{s_p}^p\subset B^{s_p}_{p,p}$ follows from the
Littlewood--Paley inequality for $p\ge2$.

We pass from the cosine to the half-wave by temporal projection. Let
$\rho\in C_c^\infty((-2,2))$ equal one on $[-1,1]$ and $P_+$
be the positive temporal frequency projection. For
$\lambda>0$,
\[
 2P_+[\rho(t)\cos(t\lambda)]-\rho(t)e^{it\lambda}
 = -P_-[\rho(t)e^{it\lambda}]+P_+[\rho(t)e^{-it\lambda}].
\]
The right side is $O_A((1+\lambda)^{-A})$ uniformly in $t$,
by integrating the tails of $\widehat\rho$. Substituting
$\lambda=\sqrt H$ gives a uniformly $L^p$-bounded error:
the Hermite eigenfunctions have polynomial bounds on
$\|h_\nu\|_p\|h_\nu\|_{p'}$, by the ladder identities (see \cite{ThangaveluBook}),
polynomial weights and Sobolev embedding, whereas the
scalar factors decay to arbitrary order in $|\nu|$.
The spectral error estimate also holds at $p=1$; for $1<p<\infty$ boundedness of the projection gives
\begin{equation}\label{eq:half-transfer}
 \|U_H(t)f\|_{L^p([-1,1]\times\R^d)}
 \lesssim_p \|C_H(t)f\|_{L^p([-2,2]\times\R^d)}+\|f\|_p.
\end{equation}
This proves sufficiency in Theorem~\ref{thm:besov} for $p>p_c$,
since $B^{s_p}_{p,q}\subset B^{s_p}_{p,p}$ for $q\le p$.

\section{Sharpness}\label{sec:sharpness}

\begin{proof}[Proof of Proposition~\ref{thm:main}]

Fix a unit vector $e$. Use $x=h^{-1}e+X$ and set
\[
 A_h=-h^2\Delta_X+|e+hX|^2,\qquad
 D_h b(X)=h^{-d/2}b(X/h),\qquad
 B_h=D_h^{-1}A_hD_h=-\Delta_z+|e+h^2z|^2 .
\]
The operator $A_h$ is unitarily equivalent to $h^2H$. In
particular $\|A_h^{-1/2}\|_{2\to2}\le d^{-1/2}h^{-1}$.
Take $b$ with a smooth Fourier transform supported in
$1<|\xi|<2$, nonzero on an open ball. Write
$\omega(\xi)=\sqrt{1+|\xi|^2}$ and $v=\nabla\omega$.
Use the unitary Fourier transform. Choose $\rho\in C_c^\infty$
equal to one for $|X|\le3$. For $|s|\le2$ define
\[
 \begin{aligned}
 W_h(s,X)&=(2\pi h)^{-d/2}
 \int e^{i(X\cdot\xi+s\omega(\xi))/h}\rho(X)a(s,X,\xi)\,d\xi,\\
 a(s,X,\xi)&=\widehat b(\xi)
 \exp\!\left(\frac{i}{\omega(\xi)}
       \left(se\cdot X+\tfrac12 s^2 e\cdot v(\xi)\right)\right).
 \end{aligned}
\]
We will use
\begin{equation}\label{eq:compare}
 \sup_{|s|\le2}\|W_h(s)-e^{is\sqrt{A_h}/h}D_h b\|_2\lesssim h .
\end{equation}
The transport equation
$i\omega(\partial_s-v\cdot\nabla_X)a+e\cdot X\,a=0$
cancels the terms of order $h$ in $(h^2\partial_s^2+A_h)W_h$.
Derivatives of $\rho$ are supported where $|X+sv|\ge1$.
Integration by parts in $\xi$ makes these terms $O(h^L)$ in
$L^2$ for every $L$. The remaining terms are $h^2$ times integrals
with uniformly smooth amplitudes on a fixed compact set in $(X,\xi)$.
Such integrals, with the prefactor $(2\pi h)^{-d/2}$, are bounded
in $L^2_X$: after transforming in $X$ and putting $\xi=h\eta$,
the kernel is dominated by $C_M\langle\zeta-\eta\rangle^{-M}$
acting on $h^{d/2}\mathbf1_{\{1<h|\eta|<2\}}$, in modulus.
Young's inequality applies. The residual $F_h$ is consequently
$O(h^2)$ in $L^2$, uniformly in $s$.

For $F$ supported in the fixed support of $\rho$ we have
\[
 \|A_h^{-1/2}F\|_2\lesssim\|F\|_2,
\]
by duality and the quadratic form inequality
$\|\,|e+hX|A_h^{-1/2}g\|_2\le\|g\|_2$. At $s=0$ the position
error is $O(h^L)$ for every $L$ by the Schwartz tail. In the
velocity error $h\partial_s W_h(0)-i\sqrt{A_h}D_h b$, the cutoff
creates another Schwartz tail and the amplitude derivative gives
$hG_h$, where $\|G_h\|_2\lesssim1$ and $G_h$ is supported where
$\rho$ is supported. The remaining term has size $O(h^2)$ in $L^2$
by
\[
 \|(\sqrt{B_h}-\sqrt{1-\Delta})b\|_2\lesssim h^2 .
\]
Indeed, putting $B_0=1-\Delta$, the square-root difference on $b$
is the integral of
$\pi^{-1}u^{1/2}(B_h+u)^{-1}(2h^2e\cdot z+h^4|z|^2)
(B_0+u)^{-1}b$ over $u>0$. Its norm is at most
$Ch^2u^{-1/2}(1+u)^{-1}$, by Fourier differentiation on the fixed
support and the positive resolvent bound. Thus the scaled velocity
error after $A_h^{-1/2}$ is $O(h)$, using the global inverse bound
for the Schwartz tail and the square-root difference.
In the wave Duhamel formula the residual costs at most
$h^{-1}\int_0^{|s|} O(h^2)\,du$. This proves \eqref{eq:compare}.

\par

Let $t_0=1/2$ and define
$f_h(h^{-1}e+X)=W_h(-t_0,X)$. At $s=-t_0$ the Hessian in $\xi$
is uniformly nondegenerate on the frequency support.
Indeed $\nabla^2\omega$ has radial eigenvalue $\omega^{-3}$ and
tangential eigenvalues $\omega^{-1}$. Stationary phase and
nonstationary integration by parts give $\|f_h\|_\infty\lesssim1$
and, for integer $j\ge0$,
$\|\partial_X^j f_h\|_\infty\lesssim_j h^{-j}$, where any
derivative of order $j$ is allowed. The support has fixed volume.
Thus $\|f_h\|_{L_s^p}\lesssim_{s,p}h^{-s}$ for $s\ge0$ and
$1<p<\infty$, by interpolation of Bessel potential spaces.

By \eqref{eq:compare} and unitarity, at $t=t_0+\tau$ the half-wave
on $f_h$ is $W_h(\tau)$ plus an $O(h)$ error in $L^2_X$, uniformly
for $0\le\tau\le1/4$. For the cosine it is
$\tfrac12[W_h(\tau)+W_h(-2t_0-\tau)]$ with the same size error.
Choose a compact ball $E$ of positive measure in the image
under $-v$ of a ball on which $|\widehat b|\ge c>0$. For
$X=\tau Y$, $Y\in E$, the phase of $W_h(\tau)$ is
$\tau(Y\cdot\xi+\omega(\xi))$. Stationary phase with parameter
$\tau/h$ gives
\[
 |W_h(\tau,\tau Y)|\gtrsim \tau^{-d/2},
 \qquad Y\in E,\quad C_0h\le\tau\le \tau_0 ,
\]
for large fixed $C_0$ and small fixed $\tau_0$. The leading
coefficient is uniformly bounded below and the remainder is
$O(\tau^{-d/2}h/\tau)$. On this set the other branch in the cosine
is rapidly decreasing in $h$, since $|v|$ is bounded below on the
support and $|X|\lesssim\tau_0$.

At each such $\tau$, Chebyshev's inequality removes at most
$Ch^2\tau^d$ from the spatial set $\tau E$, of measure
$|E|\tau^d$. On the remaining set the exact solution has modulus
at least $c_1\tau^{-d/2}$. Consequently,
\begin{equation}\label{eq:lower}
 \|Tf_h\|_{L^p([0,1]\times\R^d)}^p
 \gtrsim \int_{C_0h}^{\tau_0}\tau^{d-dp/2}\,d\tau .
\end{equation}
At $p=p_c$ the exponent in \eqref{eq:lower} is $-1$; at $p>p_c$
the integral is bounded below by $c_p h^{d+1-dp/2}$.
Restricting to $C_0h\le\tau\le2C_0h$ gives
$\|Tf_h\|_{L^{p,\infty}([0,1]\times\R^d)}\gtrsim h^{-s_p}$.
The bound $\|f_h\|_{L_s^p}\lesssim h^{-s}$ thus forces
$s\ge s_p$ even in weak type for $p>p_c$, $s\ge0$.

For the Lorentz assertion, each dyadic interval $[r,2r]$ in
$[C_0h,\tau_0]$ gives a level set of measure at least $c_2r^{d+1}$
at level $c_3r^{-d/2}$. In the Lorentz distribution integral
the quantity $\lambda |\{|Tf_h|>\lambda\}|^{1/p_c}$ is bounded
below on an interval of levels with fixed logarithmic length
just below this level. Keeping, if necessary, a fixed fraction
of the dyadic $r$ makes these intervals disjoint. There are
$\gtrsim\log(1/h)$ such intervals. This proves the claimed
lower bound for all finite $q$.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:zero}]
Write $I=[0,1]$, $C_0(t)=\cos(t|D|)$, $C_H(t)=\cos(t\sqrt H)$,
and $S_0(t)=|D|^{-1}\sin(t|D|)$. For smooth $f$ supported in
$B(0,2\sqrt d)$, finite propagation and free Duhamel give
\[
 C_0(t)f=C_H(t)f+\int_0^t S_0(t-r)V_0 C_H(r)f\,dr,
 \qquad t\in I,
\]
where $V_0\in C_c^\infty$ equals $|x|^2$ on
$B(0,2\sqrt d+2)$. The sign follows by writing the Hermite
equation as the free wave equation with source $-|x|^2 C_H(t)f$.
The Volterra operator on the right is bounded on joint
$L^q(I\times\R^d)$ when $(d-1)|1/q-1/2|<1$. Indeed the
low-frequency sine multiplier has a uniformly integrable
kernel, and at frequency $2^j$ its $L^q$ operator norm
is $O(2^{j((d-1)|1/q-1/2|-1)})$ by the fixed-time wave
estimate, uniformly on $0\le t\le1$. To see the uniformity,
dilate the $j$th annulus to unit size: the wave multiplier
there costs at most $(1+2^jt)^{(d-1)|1/q-1/2|}$ and the sine
denominator contributes $2^{-j}$. Sum in $j$ and use Young's
inequality in time. Real interpolation between two such
$q$ with $q_0<p<q_1$ gives boundedness on joint
$L^{p,\infty}$. In particular,
\begin{equation}\label{eq:weak-transfer}
 \|C_0(t)f\|_{L^{p,\infty}(I\times\R^d)}
 \lesssim_p \|C_H(t)f\|_{L^{p,\infty}(I\times\R^d)}.
\end{equation}

By \cite[Proposition 8.2 and Appendix C]{OpenAI}, in $d$
spatial dimensions the free half-wave has annular examples
$h_N$ with $\|h_N\|_p=1$ and joint weak norm at least
$c_{d,p}(\log N)^{(d-1)(1/2-1/p)}$ for
$2<p\le 2d/(d-1)$. We use this only up to $p_c$.
A fixed spacetime dilation moves their time interval
$[1,2]$ to $[1/4,1/2]$ while changing the ratio by a fixed
factor and leaving $|\xi|\sim N$.
With $a=c/N$ and $c>0$ sufficiently small but fixed, the
annular identity
\[
 \sin(t|D|)h_N
 =C_0(t)\cot(a|D|)h_N-C_0(t+a)\csc(a|D|)h_N
\]
shows that one of $h_N,\cot(a|D|)h_N,\csc(a|D|)h_N$ has
free cosine weak norm on $I$ at least a fixed multiple of
the same lower bound. We use smooth annular cutoffs in
the last two multipliers; both $L^p$ norms are uniformly
bounded. Also, $t,t+a\in I$ for the whole dilated interval.

For such a Schwartz input $g$, take a smooth partition of
unity $\{\zeta_k\}$ subordinate to translates of a fixed cube
contained in $B(0,2\sqrt d)$. At any $(x,t)\in\R^d\times I$,
only $O_d(1)$ of the functions $C_0(t)(\zeta_k g)$ are nonzero
by finite propagation. Summing the distribution functions gives
\[
 \|C_0(t)g\|_{L^{p,\infty}(I\times\R^d)}^p
 \lesssim_d
 \sum_k\|C_0(t)(\zeta_k g)\|_{L^{p,\infty}(I\times\R^d)}^p,
 \qquad
 \sum_k\|\zeta_k g\|_p^p\lesssim_d\|g\|_p^p.
\]
Thus one nonzero piece has weak norm divided by input norm
at least a fixed multiple of the original ratio. Translate
that piece back to the fixed ball, normalize it, and apply
\eqref{eq:weak-transfer}. This gives the asserted cosine lower
bound. Since $H$ is real,
$2C_H(t)f=e^{it\sqrt H}f+\overline{e^{it\sqrt H}\overline f}$.
At least one of $f$ and $\overline f$ therefore gives the
same lower bound up to a constant for the Hermite half-wave.
\end{proof}

Finally, let $2\le p<\infty$ and $s<0$. Choose
$\phi\in C_c^\infty(B(0,1))$ with $\|\phi\|_2=1$ and
$|\phi|\ge c>0$ on a set $E$ of positive measure.
Put $\phi_a(x)=a^{-d/2}\phi(x/a)$ for small fixed $a>0$,
$f_N(x)=e^{iNx_1}\phi_a(x-N^3e_1)$ and
$\lambda_N=(N^6+N^2)^{1/2}$. Direct differentiation gives
\[
 \| (H-\lambda_N^2)f_N\|_2
 \le2aN^3+a^2+2N\|\partial_1\phi_a\|_2+\|\Delta\phi_a\|_2.
\]
By spectral calculus, $\|(\sqrt H-\lambda_N)f_N\|_2\le2a+o(1)$.
Uniformly for $0\le t\le1$, the $L^2$ errors between the
two solutions and $\cos(t\lambda_N)f_N$, $e^{it\lambda_N}f_N$
are therefore at most $2a+o(1)$. For the cosine restrict to
the times $|\cos(t\lambda_N)|\ge1/2$, of uniformly positive
measure; for the half-wave use all times. On $N^3e_1+aE$
the comparison term has modulus at least $(c/2)a^{-d/2}$.
Chebyshev's inequality deletes at most $Ca^{d+2}$ from
this set of measure $a^d|E|$. Fix $a$ small, then let $N$
be large. It follows that $\|Tf_N\|_{L^{p,\infty}([0,1]\times\R^d)}
\gtrsim_{a,p}1$. However, after translation and demodulation,
the Fourier transform of $J^sf_N$ is
$\langle\xi+Ne_1\rangle^s\widehat{\phi_a}(\xi)$.
Splitting at $|\xi|=N/2$ shows convergence to zero in the
Schwartz topology, hence $\|f_N\|_{L_s^p}\to0$.

\begin{proof}[Necessity in Theorem~\ref{thm:besov} for $p>p_c$]
Take the packets in Proposition~\ref{thm:main} with $h=2^{-j}$
and write $F_j=2^{-js_p}f_{2^{-j}}$. For all sufficiently large
$j$ the initial supports, enlarged by the propagation distance
on $[0,1]$, are disjoint. By \eqref{eq:lower} and finite speed
of propagation,
\[
 \Big\|C_H(t)\sum_{j\in I}F_j\Big\|_{L^p([0,1]\times\R^d)}
       \gtrsim |I|^{1/p}
\]
for every finite set $I$ of such indices.

We verify the required Fourier localization. Let $P_k$ be the
inhomogeneous dyadic projections, $k\ge0$. After translating
the centre to the origin, the Fourier transform of
$f_{2^{-j}}$ is an integral of the Fourier transform in $X$
of its compact amplitude at $\zeta-2^j\xi$, multiplied by
$O(2^{jd/2})$ and a phase of modulus one. If $k\le j-C$,
then $|\zeta-2^j\xi|\gtrsim 2^j$ on the two frequency supports.
The Fourier transform in $X$ of the amplitude, and its fixed
$\zeta$ derivatives, have arbitrarily rapid decay there.
Integration by parts in the inverse transform of $P_kf_{2^{-j}}$
therefore gives $\|P_kf_{2^{-j}}\|_p\lesssim_B 2^{kd}2^{-Bj}$
for arbitrary $B$. For $k\ge j+C$ the derivative estimates
on $f_{2^{-j}}$ yield the bound $C_M2^{-M(k-j)}$ by
applying the annular multiplier $P_k(-\Delta)^{-M/2}$
with $M$ even. The bounded number of remaining diagonals
are controlled by $\|f_{2^{-j}}\|_p\lesssim1$.
In particular,
\[
 2^{ks_p}\|P_kF_j\|_p\lesssim 2^{-c|k-j|}
\]
for some $c>0$. For $q>p$ we may thus use Young's sequence
inequality to bound $\|\sum_{j\in I}F_j\|_{B^{s_p}_{p,q}}$
by $C|I|^{1/q}$, with the usual convention at infinity.
Letting $|I|$ tend to infinity excludes $q>p$ for the cosine.
An estimate for the half-wave would imply the cosine estimate
by conjugation and the reality of $H$.
\end{proof}

\section{The range \texorpdfstring{$p<2$}{p<2}}\label{sec:small-p}

Let $1<p<2$ and $a_p=d(1/p-1/2)$. We prove
\eqref{eq:intro-target} at $s=a_p$ on any fixed slab
$[-T,T]$. Tile $\R^d$ by the unit cubes $Q_k$,
$k\in\mathbb Z^d$, and let $Q_k^*$ be their concentric
enlargements by a fixed amount exceeding $T$. Choose translates
$\zeta_k$ of a fixed smooth cutoff, equal to one on $Q_k^*$.
Finite propagation for $\partial_t^2+H$ and the $L^2$ spectral
bound give
\[
 \|C_H(t)f\|_{L^p([-T,T]\times Q_k)}
 \lesssim_T\|C_H(t)(\zeta_k f)\|_{L^2([-T,T]\times\R^d)}
 \lesssim_T\|\zeta_k f\|_2 .
\]
By the Sobolev embedding $L_{a_p}^p\subset L^2$ and localization,
\[
 \sum_k\|\zeta_k f\|_2^p
 \lesssim \sum_k\|\zeta_k f\|_{L_{a_p}^p}^p
 \lesssim \|f\|_{L_{a_p}^p}^p .
\]
For the last inequality, choose an integer $M>a_p$. The map
$f\mapsto(\zeta_k f)_k$ is bounded from $W^{j,p}$ to
$\ell^p(W^{j,p})$ for $j=0,M$, by the product rule and bounded
overlap. Complex interpolation at $a_p/M$ gives the asserted
bound for Bessel potential spaces. Thus
\[
 \|C_H(t)f\|_{L^p([-T,T]\times\R^d)}
 \lesssim_T\|f\|_{L_{a_p}^p}.
\]
The half-wave estimate follows from \eqref{eq:half-transfer}.
Also, by the Littlewood--Paley inequality,
\[
 B^{a_p}_{p,q}\subset B^{a_p}_{p,p}\subset L_{a_p}^p,
 \qquad 0<q\le p,\quad 1<p<2.
\]
This gives the asserted Besov bound.

We next prove the strong estimate at $p=1$ and $s=d/2$.
A uniform fixed-time estimate on a single annulus is not
sufficient for this endpoint. We need the dependence on the mass.

For $N=2^j\ge2$, $m\ge0$ and a smooth fixed annular cutoff $\chi$,
write
\[
 K_{m,N}(t,x)=\mathcal F^{-1}
 \big[e^{it\sqrt{m^2+|\xi|^2}}\chi(\xi/N)\big](x).
\]
For $|t|\le T$ we claim
\begin{equation}\label{eq:p1-band}
 N^{-d/2}\|K_{m,N}(t,\cdot)\|_1\lesssim_T
 B_N(m):=
 \begin{cases}
 N^{-1/2}+m/N,&0\le m\le N,\\
 N^{-d/2}+(N/m)^{d/2},&m>N .
 \end{cases}
\end{equation}
The same bound holds with $-t$ in place of $t$.

Let $\mu=m/N\le1$ and $\delta=N^{-1/2}$. Decompose the
unit annulus into $O(N^{(d-1)/2})$ angular sectors of aperture
$\delta$. Rotate each sector and put $\xi=N(u,\delta v)$,
where $u\sim1$ and $|v|\lesssim1$. Affine changes of the
frequency variable and removal of a linear phase do not
change the $L^1$ kernel norm. The resulting phase is
\[
 \Theta(u,v)
 =tN\frac{\mu^2+\delta^2|v|^2}
 {\sqrt{u^2+\mu^2+\delta^2|v|^2}+u}.
\]
Set $A=1+N\mu^2$. On the fixed transformed support,
\[
 |\partial_u^k\Theta|\lesssim_{k,T} A,\qquad
 |\partial_u^k\partial_v^\beta\Theta|\lesssim_{k,\beta,T}1
 \quad (|\beta|\ge1),
\]
since $N\delta^2=1$. The transformed sector cutoffs $b$
have uniformly bounded derivatives. By weighted
Cauchy--Schwarz and Plancherel, for an integer $L>d/2$,
\[
 \|\mathcal F^{-1}(e^{i\Theta}b)\|_1
 \lesssim A^{1/2}
 \sum_{k+|\beta|\le L}
 A^{-k}\|\partial_u^k\partial_v^\beta(e^{i\Theta}b)\|_2
 \lesssim A^{1/2}.
\]
Indeed, the weight is $(1+|x_1/A|^2+|x'|^2)^{L/2}$.
Summing the sectors gives the first line of
\eqref{eq:p1-band}, because
$N^{-1/2}(1+N\mu^2)^{1/2}\le N^{-1/2}+\mu$.
For $m>N$, remove the constant phase $tm$.
All positive-order derivatives in $\eta=\xi/N$ of
$t(\sqrt{m^2+N^2|\eta|^2}-m)$ are $O_T(N^2/m)$.
The same weighted Plancherel argument, with scale
$1+N^2/m$ in every direction, gives the second line.
In particular,
\begin{equation}\label{eq:p1-sum}
 \sup_{m\ge0}\sum_{j\ge1} B_{2^j}(m)<\infty.
\end{equation}
For $N\ge m$, sum $N^{-1/2}+m/N$; for $N<m$, sum
$N^{-d/2}+(N/m)^{d/2}$.

Let $g=J^{d/2}f$. We first work on a fixed observation cube
$Q_k$ of side one, centered at $x_k$, and on a time slab
$[-2,2]$. Write $m=|x_k|$ and $g_N=J^{-d/2}P_N g$,
where $P_N$ are smooth annular projections with $N=2^j$.
Use the construction in Appendix~\ref{sec:reverse} for the
cosine on this cube. For each $N\ge2$, in translated
coordinates it gives two operators $F_{\pm,N}$ with phases
$x\cdot\xi\pm t\sqrt{m^2+|\xi|^2}$, and a remainder $E_N$:
\[
 C_H(t)g_N=F_{+,N}g_N+F_{-,N}g_N+E_N
 \quad\text{on }[-2,2]\times Q_k .
\]
The construction applies to $g_N$ independently of $p$.
Its remainder estimate at $p=1$ follows from the amplitude bounds: with $K=m+N$ and $M$
transport corrections, each local $H^r$ norm of the
forcing and velocity errors is bounded by
$C_r N^{r+d}K^{-M}\|g\|_1$. This follows by integration of
the compact annular symbol against
$|\widehat g|\le\|g\|_1$; spatial derivatives cost at
most $N^r$. The extra factor $N^{-d/2}$ from $J^{-d/2}$
can be dropped here. Cut the errors off on a fixed larger
cube, then use the constant-mass wave energy estimate and
Gr\"onwall's inequality as in that appendix. Taking $r>d/2$
and $M$ sufficiently large gives, for any $L>0$,
\begin{equation*}
 \sup_{|t|\le2}\|E_N(t)\|_{L^\infty(Q_k)}
 \lesssim_L N^{-L}\|g\|_1 .
\end{equation*}
All constants are independent of $x_k$.

Insert the annular cutoff into the amplitude of each $F_{\pm,N}$.
The symbol $N^{d/2}J^{-d/2}$ on this annulus has uniform
normalized derivatives. Expanding the resulting amplitude
in a Fourier series in $\xi/N$ gives coefficients
$c_b(x,t)$ with
$\|c_b\|_\infty\lesssim(1+|b|)^{-d-1}$. Each term is
$N^{-d/2}$ times a translate by a fixed multiple of $b/N$
of the convolution with $K_{m,N}(\pm t,\cdot)$, with a
slightly enlarged annular cutoff. Hence
\begin{equation}\label{eq:p1-near}
 \|F_{\pm,N}g_N\|_{L^1([-2,2]\times Q_k)}
 \lesssim B_N(m)\|g\|_1.
\end{equation}

We also estimate the positive temporal projection of the
cosine, without using its $L^1$ boundedness. Choose
$\psi\in C_c^\infty((-2,2))$, equal to one on $[-1,1]$.
For $\sigma=\pm1$, the time Fourier transform of
$\psi(t)F_{\sigma,N}g_N$ has rapidly decreasing amplitude
when $\sigma\tau\le0$. In fact
$|\tau-\sigma\sqrt{m^2+|\xi|^2}|\gtrsim |\tau|+K$
on the annulus, and all fixed time derivatives of the
cutoff amplitude are uniformly bounded. Integrating in
$\tau$ and $\xi$, using $|\widehat g|\le\|g\|_1$,
gives
\[
 \|P_{-\sigma}^t(\psi F_{\sigma,N}g_N)\|_
 {L^\infty([-1,1]\times Q_k)}
 \lesssim_L N^{-L}\|g\|_1 .
\]
Here $P_{-\sigma}^t$ is projection onto the temporal
frequency half-line of sign $-\sigma$. For the remainder
we use $L^2$ boundedness in time and the finite measure
of the observation cube and time interval:
\[
 \|P_+^t(\psi E_N)\|_{L^1([-1,1]\times Q_k)}
 \lesssim\|\psi E_N\|_{L^2(\R\times Q_k)}
 \lesssim_L N^{-L}\|g\|_1.
\]
Since $P_+^t(\psi F_{+,N}g_N)=\psi F_{+,N}g_N-
P_-^t(\psi F_{+,N}g_N)$, the bounds
\eqref{eq:p1-sum}--\eqref{eq:p1-near} apply to the projected
cosine as well. For the low-frequency part
$g_0=J^{-d/2}P_0g$, the convolution kernel is in $L^2$,
so $\|g_0\|_2\lesssim\|g\|_1$. The $L^2$ spectral bound
and the $L^2$ temporal projection estimate give the same local
$L^1$ conclusion. For Schwartz $g$, the annular sums converge
in $L^2$ before and after the cutoff temporal projection.
By \eqref{eq:p1-sum} and Fatou's lemma,
\begin{equation}\label{eq:p1-local}
 \begin{aligned}
 \|C_H(t)J^{-d/2}g\|_{L^1([-1,1]\times Q_k)}
 &+\|P_+^t(\psi C_H(t)J^{-d/2}g)\|_{L^1([-1,1]\times Q_k)}
 \lesssim \|g\|_1 .
 \end{aligned}
\end{equation}
To sum \eqref{eq:p1-local} over $k$, let $Q_k^*$ be the concentric cube containing the
backward domains of dependence of $Q_k$ for $|t|\le2$.
Let $\zeta_k$ equal one on a slightly larger cube,
so $\operatorname{dist}(Q_k^*,\operatorname{supp}(1-\zeta_k))\ge1$,
and the supports of the $\zeta_k$ have bounded overlap.
Apply \eqref{eq:p1-local} to $\zeta_k g$. For the remaining
input $g^{(k)}=(1-\zeta_k)g$, the Bessel kernel
$\mathcal F^{-1}(\langle\xi\rangle^{-d/2})$ decreases
faster than any power for $|x|\ge1$. Consequently, for
any $M>d$,
\[
 \|J^{-d/2}g^{(k)}\|_{L^2(Q_k^*)}
 \lesssim_M\sum_{\ell\in\mathbb Z^d}
 (1+|k-\ell|)^{-M}\|g\|_{L^1(Q_\ell)}.
\]
Finite propagation and the spectral bound imply
\[
 \|\psi C_H(t)J^{-d/2}g^{(k)}\|_{L^2(\R\times Q_k)}
 \lesssim\|J^{-d/2}g^{(k)}\|_{L^2(Q_k^*)}.
\]
For its temporal projection use $L^2$ boundedness once more.
Summing over $k$ proves
\[
 \|C_H(t)f\|_{L^1([-1,1]\times\R^d)}
 +\|P_+^t(\psi C_H(t)f)\|_{L^1([-1,1]\times\R^d)}
 \lesssim \|J^{d/2}f\|_1 .
\]
The spectral error in the identity preceding
\eqref{eq:half-transfer} is bounded also on $L^1$,
by the polynomial $L^1$ and $L^\infty$ bounds of Hermite
eigenfunctions and the arbitrary decay of its scalar
coefficients. Since $J^{-d/2}$ is convolution with an
integrable kernel, it follows that
\[
 \|U_H(t)f\|_{L^1([-1,1]\times\R^d)}
 \lesssim \|f\|_{L_{d/2}^1}.
\]
This proves the strong Bessel potential endpoint. Higher
regularity follows by convolution with the Bessel kernel of
order $s-d/2$. Finally,
$B^{d/2}_{1,q}\subset B^{d/2}_{1,1}\subset L_{d/2}^1$
when $0<q\le1$, by the annular multiplier bound and
the triangle inequality.

For necessity, let $1\le p<2$. We use the parametrix in \eqref{eq:compare},
now with a packet concentrated at $h^{-1}e$. Choose
$\widehat b\in C_c^\infty(\{1<|\xi|<2\})$, supported in a
small ball in $\{\xi\cdot e>0\}$, and bounded away from zero
on a smaller ball. With the notation of Section~\ref{sec:sharpness} set
\[
 g_h(h^{-1}e+X)=\rho(X)D_h b(X).
\]
The cutoff changes $D_hb$ by $O(h^L)$ in every fixed
Schwartz seminorm, for every $L>0$. By Fourier localization
of $D_hb$ and scaling, for each real $s$,
\[
 \|g_h\|_{L_s^p}\lesssim h^{a_p-s}.
\]
In fact the multiplier $h^s J^s$ restricted to
$1<h|\xi|<2$ has uniformly bounded convolution norm.

Let $E$ be a compact ball of positive measure contained
in the image of the smaller frequency ball under $-v$,
where $v=\nabla\sqrt{1+|\xi|^2}$. For $1/4\le t\le1/2$
and $X=tY$, $Y\in E$, stationary phase gives
\[
 |W_h(t,tY)|\gtrsim 1,\qquad
 |W_h(-t,tY)|\lesssim_L h^L .
\]
The second estimate follows from $Y\cdot e<0$ and
$v(\xi)\cdot e>0$ on $\operatorname{supp}\widehat b$.
By \eqref{eq:compare} and the $L^2$ spectral bound,
$U_H(t)g_h$ and $C_H(t)g_h$, in the translated coordinates,
differ from $W_h(t)$ and $\tfrac12(W_h(t)+W_h(-t))$,
respectively, by $O(h)$ in $L^2_X$. At each $t$,
Chebyshev's inequality removes a set of measure $O(h^2)$
from $tE$. Consequently
\[
 \|Tg_h\|_{L^{p,\infty}([0,1]\times\R^d)}\gtrsim 1,
 \qquad T\in\{C_H(t),U_H(t)\}.
\]
Thus even a weak estimate requires $s\ge a_p$.

Finally set $g_j=g_{2^{-j}}$ for all sufficiently large $j$.
Their supports, enlarged by the propagation distance, are
pairwise disjoint. For every finite set $I$ of these indices,
\[
 \Big\|C_H(t)\sum_{j\in I}g_j\Big\|_{L^p([0,1]\times\R^d)}
 \gtrsim |I|^{1/p}.
\]
For the inhomogeneous annular projections $P_k$, $k\ge0$,
\[
 2^{ka_p}\|P_kg_j\|_p\lesssim 2^{-c|k-j|}.
\]
Indeed the uncut packet has Fourier support in
$\{2^j<|\xi|<2^{j+1}\}$ and $L^p$ norm $O(2^{-ja_p})$.
The cutoff error, after translation, has every fixed
Schwartz seminorm $O_L(2^{-jL})$. For $k\le j-C$ this
gives arbitrary decay in $j$; for $k\ge j+C$ it also
gives arbitrary decay in $k$ by applying $P_k(-\Delta)^{-M/2}$
to its derivatives. Young's sequence inequality now gives
\[
 \Big\|\sum_{j\in I}g_j\Big\|_{B^{a_p}_{p,q}}
 \lesssim |I|^{1/q},\qquad q>p,
\]
with the usual interpretation at $q=\infty$. This excludes
$q>p$ for the cosine and hence for the half-wave, by
conjugation and the reality of $H$.

\subsection{Hardy--Sobolev estimates}\label{sec:hardy}

Let $0<p<1$, $D=d(1/p-1)$ and $a_p=D+d/2$.
We use the local Hardy space $h^p$ of Goldberg \cite{Goldberg}.
Its maximal quasi-norm is
\[
 \|g\|_{h^p}=\left\|\sup_{0<u\le1}|\phi_u*g|\right\|_p,
 \quad \phi_u(x)=u^{-d}\phi(x/u),
\]
for a fixed $\phi\in\mathcal S$ with $\int\phi=1$.
We use the local atomic decomposition with $(p,2)$ atoms
$a$ supported in $B(c,r)$, $0<r\le1$, satisfying
\[
 \|a\|_2\lesssim r^{d/2-d/p},\qquad
 \int (y-c)^\beta a(y)\,dy=0\quad(|\beta|\le L)
\]
when $r<1$, where $L=\lfloor D\rfloor$. Atoms of radius one
need no moment conditions. The atomic coefficients
have $\ell^p$ quasi-norm controlled by the $h^p$ quasi-norm,
and the decomposition converges in $\mathcal S'$.

We prove the Hardy--Sobolev assertion in
Theorem~\ref{thm:upper} for $s\ge a_p$.
First, for every atom $a$,
\begin{equation}\label{eq:hardy-L2}
 \|J^{-s}a\|_2\lesssim 1 .
\end{equation}
For $r=1$ this follows from the $L^2$ bound. For $r<1$,
cancellation and Cauchy--Schwarz give
\[
 |\widehat a(\xi)|\lesssim r^{-D}
       \min\{1,(r|\xi|)^{L+1}\}.
\]
At $s=a_p$, using $L+1>D$ and Plancherel,
\[
 \begin{aligned}
 \int_{|\xi|\le r^{-1}}\langle\xi\rangle^{-2a_p}
           |\widehat a(\xi)|^2\,d\xi
 &\lesssim r^{2(L+1-D)}
   \int_0^{r^{-1}}(1+v^2)^{-a_p}v^{2L+2+d-1}\,dv
 \lesssim1,\\
 \int_{|\xi|>r^{-1}}\langle\xi\rangle^{-2a_p}
           |\widehat a(\xi)|^2\,d\xi
 &\lesssim r^{2a_p}\|a\|_2^2\lesssim1 .
 \end{aligned}
\]
Larger $s$ gives a smaller integral.

Let $G_s$ be the convolution kernel of $J^{-s}$.
Its derivatives of every fixed order decrease faster than any
power on $|x|\ge1$. Taylor's formula, the atom moments and
$\|a\|_1\lesssim r^{-D}$ show that, for $|x-c|\ge3$ and
any $M>0$,
\begin{equation}\label{eq:hardy-tail}
 |J^{-s}a(x)|\lesssim_M (1+|x-c|)^{-M}.
\end{equation}
For $r<1$ the bound before dropping the radius factor is
$C_Mr^{L+1-D}(1+|x-c|)^{-M}$.
For $r=1$ the estimate follows directly from $\|a\|_1\lesssim1$.

Let $Q_k$, $k\in\mathbb Z^d$, be the unit cubes with centers
$k$, and let $Q_k^*$ be their fixed enlargements containing
the backward domains of dependence for $|t|\le2$.
With $F=J^{-s}a$ and the cutoff $\psi$ of Section~\ref{sec:small-p},
finite propagation and spectral calculus yield
\[
 \begin{aligned}
 \|\psi C_H(t)F\|_{L^2(\R\times Q_k)}
 &\lesssim\|F\|_{L^2(Q_k^*)},\\
 \|P_+^t(\psi C_H(t)F)\|_{L^2(\R\times Q_k)}
 &\lesssim\|F\|_{L^2(Q_k^*)}.
 \end{aligned}
\]
On a cube the $L^p([-1,1]\times Q_k)$ quasi-norm is
bounded by the $L^2$ norm. For the $O_d(1)$ cubes near
$c$ use \eqref{eq:hardy-L2}; on all other cubes use
\eqref{eq:hardy-tail} with $Mp>d$. Raising to the power
$p$ and summing gives
\[
 \|C_H(t)J^{-s}a\|_{L^p([-1,1]\times\R^d)}^p
 +\|P_+^t(\psi C_H(t)J^{-s}a)\|_
       {L^p([-1,1]\times\R^d)}^p\lesssim1 .
\]
The error operator $E(t)$ in the temporal projection identity
preceding \eqref{eq:half-transfer} has spectral coefficients
of arbitrarily fast decay, uniformly in $t$. The polynomial
bounds on the weighted sup norms of Hermite functions
and \eqref{eq:hardy-L2} therefore give
\[
 |E(t)J^{-s}a(x)|\lesssim_M(1+|x|)^{-M}
                    \qquad(|t|\le1).
\]
The half-wave bound on atoms follows from the identity and
the $p$-triangle inequality.

For an atomic decomposition $g=\sum_\nu\lambda_\nu a_\nu$
of $g=J^sf$, we have $\sum_\nu|\lambda_\nu|<\infty$.
By \eqref{eq:hardy-L2} the series for $J^{-s}g$
converges in $L^2$ and in $\mathcal S'$.
The spectral theorem then gives $L^2$ convergence of
both propagated sums on the time slab. The $p$-triangle
inequality and Fatou's lemma imply
\[
 \|TJ^{-s}g\|_{L^p([0,1]\times\R^d)}^p
 \lesssim\sum_\nu|\lambda_\nu|^p
 \lesssim\|g\|_{h^p}^p .
\]
This proves the Hardy--Sobolev sufficiency. By the
inhomogeneous Triebel--Lizorkin identification and lifting
property (see \cite[Chapter~2]{Triebel}),
$h_s^p=F^s_{p,2}$ with equivalent quasi-norms.
In particular,
\[
 B^{a_p}_{p,q}\subset B^{a_p}_{p,p}
      \subset F^{a_p}_{p,2}=h_{a_p}^p,\qquad 0<q\le p<1 .
\]
Here the second inclusion follows also from the pointwise
inequality for the $\ell^2$ and $\ell^p$ sums of the
dyadic pieces.

For necessity use the one-sided frequency packet $g_h$
constructed in Section~\ref{sec:small-p}, with the cutoff $\rho$ there.
The stationary phase and the $L^2$ comparison give, for
each $p>0$,
\[
 \|Tg_h\|_{L^{p,\infty}([0,1]\times\R^d)}\gtrsim1 .
\]
We estimate the quasi-norm of $g_h$ for $p<1$ without an
$L^p$ multiplier theorem. For the uncut packet in coordinates
$X=x-h^{-1}e$,
\[
 J^s D_hb(X)=h^{-s-d/2}b_{h,s}(X/h),\qquad
 \widehat b_{h,s}(\xi)=(h^2+|\xi|^2)^{s/2}\widehat b(\xi).
\]
The functions $b_{h,s}$ form a bounded family in $\mathcal S$,
with Fourier support in the same fixed annulus.
For every $M>0$,
\[
 \sup_{u>0}|\phi_u*b_{h,s}(z)|
 \lesssim_M (1+|z|)^{-M}.
\]
Indeed, all fixed derivatives of
$\widehat\phi(u\xi)\widehat b_{h,s}(\xi)$ are bounded
uniformly in $u>0$ on this annulus, by rapid decay for $u\ge1$.
Integration by parts proves the bound.
Scaling the maximal functions and using the local
Schwartz error from the spatial cutoff thus give
\[
 \|J^sg_h\|_p+\|J^sg_h\|_{h^p}\lesssim h^{a_p-s}.
\]
For the error, after translation,
$(\rho-1)D_h b=O(h^A)$ in each fixed Schwartz seminorm,
for every $A>0$, and $J^s$ is continuous on $\mathcal S$.
The local maximal quasi-norm of such an error is
$O(h^A)$, by the rapid decay of its convolutions for
$0<u\le1$. Consequently the weak estimate for $h_s^p$,
or for the ordinary quasi-norm $\|J^sf\|_p$,
requires $s\ge a_p$.

The same sharp order holds with the global Hardy norm
$\|J^sf\|_{H^p}$. Sufficiency follows from $H^p\subset h^p$.
For necessity take the uncut packet $D_hb(x-h^{-1}e)$,
which by the maximal estimate has the same global Hardy
bound. The cutoff error is $O(h^A)$ in $L^2$ for all $A$,
so the spacetime lower bound is preserved.

We show that even $s\ge a_p$ does not suffice for the
ordinary quasi-norm. Since $a_p>0$, it suffices to treat
$s>0$. Choose $\eta\in C_c^\infty(B(0,1))$ nonnegative
with integral one and put
\[
 g_\varepsilon(x)=\varepsilon^{-d}\eta(x/\varepsilon),
 \qquad f_\varepsilon=J^{-s}g_\varepsilon .
\]
Then $f_\varepsilon\in\mathcal S$ and
\[
 \|J^sf_\varepsilon\|_p
 =\|g_\varepsilon\|_p
 =\varepsilon^{d(1/p-1)}\|\eta\|_p\longrightarrow0.
\]
The Bessel kernel $G_s$ is smooth and strictly positive
away from the origin, by its heat kernel representation
\[
 G_s(x)=\frac{1}{\Gamma(s/2)}
   \int_0^\infty v^{s/2-1}e^{-v}
       (4\pi v)^{-d/2}e^{-|x|^2/(4v)}\,dv
       \qquad(x\ne0).
\]
Choose a ball $Q$ and a compactly supported smooth cutoff
$\zeta$ away from zero, equal to one on a fixed
enlargement of $Q$. Then $\zeta f_\varepsilon$ converges to
$\zeta G_s$ in $L^2$. On $Q$ we have $G_s\ge c_0>0$.
By the $L^2$ spectral continuity of the cosine at $t=0$,
there exists $t_0>0$ sufficiently small that
\[
 \sup_{0<t<t_0}\|C_H(t)(\zeta G_s)-\zeta G_s\|_2
 <\tfrac18 c_0 |Q|^{1/2}.
\]
We reduce $t_0$ so that the backward domains of dependence
of $Q$ lie in $\{\zeta=1\}$. By finite propagation and
the $L^2$ bound, for all small $\varepsilon$,
\[
 \sup_{0<t<t_0}\|C_H(t)f_\varepsilon-G_s\|_{L^2(Q)}
 <\tfrac14 c_0 |Q|^{1/2}.
\]
Chebyshev's inequality gives a spacetime set of measure
at least $\tfrac12 t_0|Q|$ on which
$|C_H(t)f_\varepsilon|\ge c_0/2$. Hence its weak $L^p$
quasi-norm is bounded below independently of $\varepsilon$.
The half-wave estimate would imply the cosine estimate,
by conjugation and the weak $L^p$ quasi-triangle inequality.
This proves the failure for every real $s$.

Finally, we verify the remaining necessity in
Theorem~\ref{thm:besov}. At $s=a_p$ and $0<p<1$ take the
compactly supported packets $g_j=g_{2^{-j}}$ of Section~\ref{sec:small-p}.
For sufficiently large $j$, their supports enlarged by the
propagation distance are disjoint. Thus for any finite set
$I$ of such indices,
\[
 \left\|C_H(t)\sum_{j\in I}g_j\right\|_{L^p([0,1]\times\R^d)}^p
 \gtrsim |I|.
\]
We have the same dyadic estimate as in Section~\ref{sec:small-p},
\[
 2^{ka_p}\|P_kg_j\|_p\lesssim 2^{-c|k-j|}.
\]
For the uncut annular packet this follows by scaling and
uniform Schwartz bounds on the finitely many overlapping
annuli; all other pieces vanish. For the cutoff error,
Schwartz seminorms after translation are $O(2^{-jA})$ for
every $A$, and the high-frequency pieces have arbitrary
additional decay in $k$, by differentiating the Fourier
transform with its annular cutoff and integrating by parts.
These arguments hold for $p<1$. Now the $p$-triangle
inequality gives
\[
 2^{ka_pp}\left\|P_k\sum_{j\in I}g_j\right\|_p^p
 \lesssim \sum_{j\in I}2^{-cp|k-j|}.
\]
For $q>p$, Young's inequality in $\ell^{q/p}$ implies
$\|\sum_{j\in I}g_j\|_{B^{a_p}_{p,q}}\lesssim |I|^{1/q}$.
This excludes $q>p$, also when $q=\infty$. As before, the
cosine obstruction implies the half-wave obstruction.

\appendix
\section{The local parametrix}\label{sec:reverse}

Write $P_N=\chi(D/N)$. Cutoffs can be enlarged slightly throughout.
Schippa \cite[Lemma~3.1 and Proposition~3.3]{Schippa} used a forward reduction based on the phase of a parametrix. The converse below also includes the reduction of the two cosine branches to a single Klein--Gordon branch.

\begin{theorem}\label{thm:reverse}
Let \(2\le p<\infty\), \(s\ge0\), and fix \(T>0\). The uniform estimates
\begin{align}
 \|\cos(t\sqrt H)P_N f\|_{L^p([-2T,2T]\times\R^d)}
   &\lesssim N^s\|f\|_p,\label{eq:reverse-herm}\\
 \|e^{it\omega_m(D)}P_N f\|_{L^p([-T,T]\times\R^d)}
   &\lesssim N^s\|f\|_p,\qquad m\ge0,\label{eq:reverse-kg}
\end{align}
are equivalent as dyadic annular estimates, allowing fixed changes of the time interval and of the annular cutoffs. In particular, a full-frequency estimate for the Hermite cosine for \(f\in L_s^p\) implies \eqref{eq:reverse-kg}.
\end{theorem}

\begin{proof}
We give the local comparison, keeping the mass uniform. For a unit cube centered at \(x_0\), translate its center to the origin and put \(m=|x_0|\), \(K=m+N\). By finite propagation, the Hermite cosine on this cube, for \(|t|\le 2T\), agrees with the solution for the potential \(m^2+q(x)\), where
\[
q(x)=\rho(x)(2x_0\cdot x+|x|^2).
\]
Here \(\rho\in C_c^\infty\) equals one on a fixed neighborhood of the cube enlarged by \(2T\). In particular,
\(\|q\|_{C^k}\lesssim_k 1+m\). No compact-support assumption on $f$ is needed.

For \(\sigma=\pm1\) set
\[
 L_\sigma=\partial_t-\sigma(\xi/\omega_m)\cdot\nabla_x,\quad
 D_0=\partial_t^2-\Delta_x,\quad
 B_\sigma=2i\sigma\omega_m L_\sigma+q .
\]
Conjugating the wave operator by \(e^{i(x\cdot\xi+\sigma t\omega_m)}\) gives \(D_0+B_\sigma\).
Solve \(B_\sigma a_{\sigma,0}=0\) with
\(a_{\sigma,0}(0)=1/2\). For \(j\ge1\) solve
\[
 B_\sigma a_{\sigma,j}=-D_0a_{\sigma,j-1},\qquad
 a_{+,j}(0)=-a_{-,j}(0)
   =-\frac{\partial_t(a_{+,j-1}+a_{-,j-1})(0)}
            {2i\omega_m}.
\]
Integrating along the straight characteristics gives
\[
 |a_{\sigma,0}|=\tfrac12,\qquad
 \big|\partial_{x,t}^{\beta}\partial_{\eta}^{\alpha}
     a_{\sigma,j}(x,t,N\eta)\big|
     \lesssim_{\alpha,\beta,j} K^{-j}
\]
on fixed time intervals and the enlarged annulus. Indeed
\(\omega_m(N\eta)\sim K\), and all derivatives in \(\eta\) of \(q/\omega_m\), \(N\eta/\omega_m\), and \(K/\omega_m\) obey uniform bounds. Define \(A_\sigma=\sum_{j=0}^M a_{\sigma,j}\) and let \(F_\sigma(t)g\) have kernel phase \(x\cdot\xi+\sigma t\omega_m(\xi)\) and amplitude \(A_\sigma\), for annular \(g\). The sum \(F_+g+F_-g\) has exactly the displacement \(g\). Its velocity error and forcing have amplitudes \(\partial_t(a_{+,M}+a_{-,M})(0)\) and \(D_0a_{\sigma,M}\), respectively.

Let $g$ be annular. Denote the velocity error and the forcing by $v_M$ and $r_M$, respectively. On a fixed enlarged cube $Q^*$,
\[
 \|v_M\|_{H^k(Q^*)}+\sup_{|t|\le2T}\|r_M(t)\|_{H^k(Q^*)}
 \lesssim_k N^{k+d+1}K^{-M}\|g\|_p,
 \qquad p\ge2.
\]
Here one inserts a smooth annular cutoff, differentiates in $x$, and expands in the normalized frequency $\eta$; the $d+1$ derivatives for summable Fourier coefficients cost $O(N^{d+1})$, since
\[
 \partial_\eta^\alpha(\omega_m(N\eta)-m)=O_\alpha(N).
\]
The inclusion $L^p(Q^*)\subset L^2(Q^*)$ gives the local Sobolev norm. Cut the errors off outside $Q^*$, chosen large enough for finite propagation. For the error equation,
\[
 \left\|\frac{\sin(t\omega_m(D))}{\omega_m(D)}\right\|_{H^k\to H^k}
 \lesssim_T(1+m)^{-1},\qquad
 \|qu\|_{H^k}\lesssim_k(1+m)\|u\|_{H^k}.
\]
By Duhamel's formula and Gr\"onwall's inequality, for $k>d/2$ and $M$ sufficiently large,
\[
 \sup_{|t|\le2T}\|C_H(t)g-F_+(t)g-F_-(t)g\|_{L^\infty(Q)}
 \lesssim_L N^{-L}\|g\|_p.
\]
All constants are uniform in $x_0$.

Take $\psi\in C_c^\infty((-2T,2T))$, $\psi=1$ on $[-T,T]$, and let $P_\pm^t$ denote the temporal frequency projections. For the wrong sign one has $|\tau-\sigma\omega_m|\gtrsim|\tau|+K$. Integration by parts in $t$ in $\widehat{\psi A_\sigma}(\tau-\sigma\omega_m)$, followed by integration in $\tau$ and Fourier expansion in $\eta$, gives
\[
 \|P_{-\sigma}^t(\psi F_\sigma g)\|_{L^p([-T,T]\times Q)}
 \lesssim_L N^{-L}\|g\|_p.
\]
Indeed, each of the fixed frequency derivatives of $\omega_m(N\eta)$ costs at most $O(N)$. By the $L^p$ boundedness of $P_+^t$ and \eqref{eq:reverse-herm},
\[
 \|F_+(t)g\|_{L^p([-T,T]\times Q)}\lesssim N^s\|g\|_p.
\]
For large $N$, $|A_+|\ge1/4$. Expand the reciprocal times an annular cutoff $\chi_2$:
\[
 \frac{\chi_2(\eta)}{A_+(x,t,N\eta)}
 =\sum_{\ell\in\mathbb Z^d}b_\ell(x,t)e^{ic\ell\cdot\eta},
 \qquad \sum_\ell\|b_\ell\|_\infty\lesssim1.
\]
Each term translates $g$ by $c\ell/N$. The positive-branch estimate gives the local form of \eqref{eq:reverse-kg}; take $x_0=me_1$ to cover every $m\ge0$.

For the translation-invariant operator use the unit-cube grid and truncate the input on a fixed enlargement of each observation cube before applying $P_N$. Since $|\nabla\omega_m|\le1$, the far kernel is dominated by
\[
 C_JN^d(1+N|x-y|)^{-J},\qquad |x-y|\ge C_T.
\]
Young's inequality and bounded overlap give \eqref{eq:reverse-kg} globally. For the forward direction expand $A_\sigma$ rather than $1/A_+$. For each $\ell$ the enlarged input cubes translated by $c\ell/N$ have bounded overlap, and the same far kernel estimate applies. The forcing and velocity errors have an annular majorant $B_M$ with
\[
 \|B_M\|_1\lesssim N^{k+d+1}K^{-M};
\]
this follows from the symbol bound for $|x-y|\le C_T$ and integration by parts elsewhere. The local error norms are dominated by those of $B_M*|g|$. Summation by bounded overlap proves the global forward estimate. Finally, joint dilation changes the annular radii and the fixed time slabs by constant factors. The construction works on every fixed slab.

\end{proof}

\section*{Acknowledgements}
This work was supported by the National Natural Science Foundation of China
(Nos. 12571109 and 12371105). It was also supported by the National Key Research and Development Program of China (No. \mbox{2022YFA1005700}).

\section*{AI disclosure}
OpenAI's ChatGPT (Codex, GPT-6) assisted with the literature search, the development and verification of mathematical arguments, and the preparation of the English text and \LaTeX{} source.

\end{document}